\documentclass[11pt,letterpaper]{article}
\usepackage[left=0.97in,right=0.97in,top=0.99in,bottom=0.96in,headheight=15pt,headsep=17pt,footskip=25pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,microtype,enumitem,needspace}
\definecolor{ink}{HTML}{112E43}
\definecolor{blueink}{HTML}{144C71}
\definecolor{accent}{HTML}{00675C}
\definecolor{graytype}{HTML}{425968}
\definecolor{pale}{HTML}{EFF6F6}
\usepackage[unicode,colorlinks=true,linkcolor=blueink,urlcolor=blueink,citecolor=blueink]{hyperref}
\hypersetup{pdftitle={Growth of the unrestricted Pythagorean Beanstalk},
 pdfauthor={Anthony Andiles},pdfsubject={Number theory},
 pdfkeywords={Pythagorean triples, integer trees, Gaussian primes, Gowers norms}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfglyphtounicode
\newcommand{\largeoptext}[2]{%
 \pdfglyphtounicode{#1text}{#2}\pdfglyphtounicode{#1display}{#2}}
\largeoptext{summation}{2211}
\largeoptext{product}{220F}
\largeoptext{integral}{222B}
\largeoptext{union}{22C3}
\pdfglyphtounicode{mapsto}{21A6}
\pdfglyphtounicode{vextendsingle}{23D0}
\pdfglyphtounicode{hatwide}{02C6}
\pdfglyphtounicode{hatwider}{02C6}
\pdfglyphtounicode{tildewide}{02DC}
\pdfglyphtounicode{tildewider}{02DC}
\newcommand{\largepairtext}[3]{%
 \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
 \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}%
 \pdfglyphtounicode{#1tp}{#3}}
\largepairtext{parenleft}{0028}{239B}
\largepairtext{parenright}{0029}{239E}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\fi
\setlist{leftmargin=1.5em,topsep=2pt,itemsep=2.5pt,parsep=0pt}
\setlist[itemize]{label=$\bullet$}
\newcommand{\topic}[3]{\par\addvspace{11pt}\Needspace{10\baselineskip}%
 \pdfbookmark[1]{#1. #3}{s#1}\phantomsection\label{sec#1}%
 \markboth{#2}{}%
 {\sffamily\bfseries\Large\color{ink}{\color{accent}#1}\enspace #3\par}\nobreak}
\newcommand{\sub}[1]{\par\addvspace{7.5pt}\Needspace{4.4\baselineskip}%
 {\sffamily\bfseries\color{blueink}#1\par}\nobreak}
\newcommand{\note}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{10pt}%
 \colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{#1}}\endgroup\par\smallskip}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}
\newcommand{\PP}{\mathcal P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ep}{\varepsilon}
\newcommand{\siev}{\Lambda_z}
\newcommand{\area}{\operatorname{area}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,#1}}
\newcommand{\paperref}[1]{\hyperlink{cite.#1}{#1}}
\begin{document}
\setlength{\abovedisplayskip}{6.5pt plus 1.5pt minus 1pt}
\setlength{\belowdisplayskip}{6.5pt plus 1.5pt minus 1pt}
\setlength{\abovedisplayshortskip}{3.5pt}
\setlength{\belowdisplayshortskip}{4pt}
\thispagestyle{empty}
\pdfbookmark[1]{The theorem and the argument}{intro}
{\sffamily\bfseries\footnotesize\color{accent}NUMBER THEORY\hfill 19 DECEMBER 2026\par}
\vspace{3pt}
{\color{accent}\hrule height 0.85pt}
\vspace{15pt}
{\sffamily\bfseries\Huge\color{ink}Growth of the unrestricted\\[3pt]Pythagorean Beanstalk\par}
\vspace{5pt}
{\sffamily\large\color{blueink}Anthony Andiles\par}
\vspace{9pt}

\textbf{Abstract.}
Start with the integers from $1$ to $n$ and repeatedly adjoin the integral hypotenuse of any two available legs. We develop the argument of MathOverflow answer 519604 to prove that the largest obtainable integer $a(n)$ is finite and that $\log a(n)/\log n\to+\infty$. A polynomial bound would yield additive prices on primes. To contradict the price inequalities, we combine a Gaussian prime sieve with a uniformity estimate for semiprimes whose first factor lies in an arbitrary subset of the primes congruent to $1$ modulo $4$ in a prescribed interval. We give the comparison for four dependent forms and deduce bounds for fourth powers of leaf labels in binary derivations.

\sub{The problem}
Let $B_n$ be the least set of positive integers that contains $1,\ldots,n$ and contains $c$ whenever it contains $a,b$ with $a^2+b^2=c^2$ and $c$ a positive integer. There is no primitivity condition. Philip Weiss [\paperref{11}] asked whether the height $a(n)=\max B_n$ is polynomially bounded. All logarithms are natural.

\note{\textbf{\color{ink}Theorem.} For each $n\ge1$ the set $B_n$ is finite. For positive integers $m,n$,
\[
     a(mn)\ge a(m)a(n),\qquad
     \lim_{n\to\infty}\frac{\log a(n)}{\log n}=+\infty.
\]
For each $n\ge2$, take any binary derivation of $D_n=a(n)$ with leaf labels $\ell_v\le n$. Counting every leaf occurrence, we have
\[
 \max_v\ell_v=D_n^{o(1)},\qquad
 \sum_v\ell_v^4=D_n^{2+o(1)}=o(D_n^3).
\]}

\sub{Origin and structure of the proof}
The limit, the pricing argument and the Gaussian construction were proposed in [\paperref{1}]. The multiplication argument also appears in [\paperref{11}]. We give the proofs below, including the integer construction behind the pricing principle. The analytic inputs include the quantitative results of [\paperref{2}--\paperref{5}].
\begin{itemize}[leftmargin=1.45em,itemsep=3.5pt]
\item \hyperref[sec1]{Sections 1--3} reduce the problem to finding four simultaneous prime factorizations. One price function must assign each hypotenuse on a finite list a value no greater than that of at least one leg.
\item \hyperref[sec4]{Sections 4--8} prove the uniformity estimate \eqref{eq1} on arbitrarily late intervals of scales, allowing for an exceptional real zero.
\item \hyperref[sec9]{Sections 9--12} use sectors and congruences to obtain the positive reference count~\eqref{eq5}.
\item \hyperref[sec13]{Sections 13--17} prove \eqref{eq6} by seven applications of Cauchy--Schwarz on lattice sums and a comparison with a Gowers cube average of order $254$.
\item \hyperref[sec18]{Sections 18--19} exclude the forbidden primes, verify the two strict price inequalities and deduce the assertion about leaves.
\end{itemize}
\clearpage

\topic{1}{Reductions}{Trees, maxima and amplification}
A \emph{preparation} of $D$ is a finite rooted full binary tree with positive integer labels and root label $D$. At each internal vertex of label $c$ the two child labels $a,b$ satisfy $a^2+b^2=c^2$. Every occurrence of a label counts separately. Write $K(t)$ for the largest leaf label of a preparation $t$ and put
\[
  \tau(D)=\min\{K(t)\mid t\text{ is a preparation of }D\}.
\]
The one-vertex tree and well-ordering give an attained minimum. Set $B_0=\varnothing$. For $n\ge0$ the roots admitting $K(t)\le n$ contain the seeds $1,\ldots,n$ and are closed under integral hypotenuses by joining two entire trees. Conversely induction from the leaves places each such root in every closed set containing the seeds. Thus $D\in B_n$ exactly when $\tau(D)\le n$.

\sub{Finiteness}
We use the divisibility argument discussed in [\paperref{11}].
Squares modulo $16$ are $0,1,4,9$. The sums of two nonzero square residues give only $2,5,8,10,13$ modulo $16$. A square vanishes modulo $16$ precisely when its base is divisible by four, and only $0+0$ among sums of square residues gives zero. Hence at least one child is divisible by four, and both are if the parent is. Induction down a tree with $4\mid D$ allows division of every label by four. In particular
\[
 4\mid D,\quad D\in B_n\quad\Longrightarrow\quad D/4\in B_{\lfloor n/4\rfloor}.
\]
Induct strongly on $n\ge1$. Take $M=\max(B_{\lfloor n/4\rfloor}\cup\{0\})$. At any last join let $y$ be a child divisible by four and $x$ the other child. The subtree at $y$ gives $y\le4M$. Since $c-x$ is a positive integer, $c\le(c-x)(c+x)=y^2\le16M^2$. A single leaf is at most $n$, so $B_n$ is finite and nonempty. In particular $a(n)=\max B_n$ exists and $a(1)=1$.

For example, if $n=4$, the divisible child at any join must equal $4$, since $B_1=\{1\}$. The factors $c-x$ and $c+x$ of $16$ have the same parity and the first is strictly smaller. Only the pair $(2,8)$ is possible, giving $x=3$ and $c=5$. Thus $B_4=\{1,2,3,4,5\}$.

\sub{Multiplication and growth}
For $x\in B_m$ and $y\in B_n$, scale a witnessing tree for $x$ by $y$. At each original leaf $v$ graft a separate copy of a tree for $y$ with leaves at most $n$, scaling this copy by $v$. Its root is exactly $vy$ and its leaves are at most $mn$. This gives $xy\in B_{mn}$, hence $a(mn)\ge a(m)a(n)$. Also $a$ is nondecreasing by inclusion of the seed sets.

A polynomial upper bound is equivalent to $a(n)\le n^E$ for some positive integer $E$ and all $n\ge1$. Increase $E$ to absorb constants and any finite exceptions at $n\ge2$. Without such a ceiling, for each integer $E\ge1$ take $m>1$ with $a(m)>m^{2E}$. For $m^k\le n<m^{k+1}$ and $k\ge1$,
\[
        a(n)\ge a(m)^k>m^{2Ek}\ge n^E .
\]
Thus $\log a(n)/\log n\to+\infty$. Conversely a ceiling bounds this ratio for $n>1$. In the absence of a ceiling, for each integer $j\ge1$ choose $m_j>1$ with $D_j=a(m_j)>m_j^j$. Its witnessing tree has largest leaf $K_j\le m_j$, so $D_j>2^j$ and $0\le\log K_j/\log D_j\le 1/j$. A ceiling would instead force $D\le a(K(t))\le K(t)^E$ in every preparation of $D$.

\topic{2}{Reductions}{Signed prices and completed branches}
Fix $0<\ep<1/2$. Suppose that every preparation $t$ of every positive integer $D$ satisfies $\log K(t)\ge\ep\log D$. Section 1 gives this bound with $\ep=1/(E+3)$ under a polynomial ceiling of degree $E$. The following finite pricing principle implements the reduction in [\paperref{1}].

\sub{Finite pricing principle}
Given any finite list of positive integer triples $a_i^2+b_i^2=c_i^2$ $(1\le i\le r)$ and any positive integer $X$, there is a function $f$ from the positive integers to $\R$ with $f(uv)=f(u)+f(v)$ for all $u,v\ge1$ and
\[
 f(p)\le\log p\quad(p\text{ prime}),\qquad f(X)\ge\ep\log X,\qquad
 f(c_i)\le\max\{f(a_i),f(b_i)\}\quad(1\le i\le r).
\]
The function may depend on the list and on $X$. Its values can be negative. If $r=0$, take $f=\log$.

\sub{An integral alternative for a fixed selection}
Let $d_{i0}=a_i$, $d_{i1}=b_i$. Choose $\sigma\in\{0,1\}^r$, write $d_i=d_{i,\sigma_i}$ and demand $f(d_i)\ge f(c_i)$ for all $i$. Let $S$ consist of the primes dividing $X\prod_{i=1}^r(c_i d_i)$. With $\nu_p$ the prime valuation, all relevant prices can be represented as
\[
              f(n)=\log n-\sum_{p\in S}u_p\nu_p(n),\qquad u_p\ge0 .
\]
Indeed a completely additive function is determined by its prime values, and outside $S$ we may take $f(p)=\log p$. To a row $h=(m,k_1,\ldots,k_r)$ of nonnegative integers associate
\[
 A_h=\prod_i c_i^{k_i},\qquad B_h=X^m\prod_i d_i^{k_i},\qquad
 v_p(h)=\nu_p(B_h)-\nu_p(A_h),\qquad G(h)=\log(B_h/A_h)-m\ep\log X .
\]
Its slack is $G(h)-\sum_{p\in S}u_p v_p(h)=f(B_h)-f(A_h)-m\ep\log X$. Nonnegative slacks on the $r+1$ unit rows give exactly the selected inequalities and the condition at $X$. Both $G$ and every $v_p$ are additive in $h$.

Eliminate the discounts one at a time. For a coordinate $p$, keep all rows with $v_p\ge0$. For every pair $h_+,h_-$ with $v_+=v_p(h_+)>0>v_-=v_p(h_-)$, adjoin the row
\[
                         (-v_-)h_+ + v_+h_- .
\]
Drop coordinate $p$ from the new system. These conditions are necessary since $u_p\ge0$ and the paired row has coefficient zero at $p$. Conversely fix a solution of the new system. Write $R(h)$ for the old slack with $u_p$ set to zero and the other remaining discounts fixed. Each positive row supplies an upper bound $R(h_+)/v_+\ge0$ for $u_p$. Every negative row supplies a lower bound $R(h_-)/v_-$. The paired inequality says exactly that each lower bound is at most each upper bound. Hence the maximum of zero and all lower bounds works, even if there are no upper bounds. Rows with zero coefficient are already satisfied.

\sub{From infeasibility to integer exchanges}
Each elimination uses nonnegative integer combinations and leaves every eliminated coefficient nonnegative. At the end, either all remaining $G(h)$ are nonnegative and back substitution gives the required discounts, or some row has $G(h)<0$ and all valuations $v_p(h)\ge0$. The latter gives
\[
                     A_h\mid B_h,\qquad
                     1\le Z=B_h/A_h<X^{m\ep}.
\]
In particular $m>0$ and $X>1$. Such a row rules out the selected inequalities, since any feasible discounts would give it nonnegative slack by additivity.

Suppose every selection fails. For each $\sigma$ choose such a row. Take a common positive multiple $m_*$ of the finitely many $m$'s and multiply each row by $m_*/m$, raising its quotient to the same power. With $k_{\sigma i}$ and $Z_\sigma$ denoting the resulting counts and quotients, we have
\[
   U=X^{m_*},\qquad U\prod_i d_{i,\sigma_i}^{k_{\sigma i}}
       = Z_\sigma\prod_i c_i^{k_{\sigma i}},\qquad
   Z_*=\max_\sigma Z_\sigma<U^\ep .
\]

\sub{Realizing every branch by an integer tree}
Put $F=\max_{\sigma,i}k_{\sigma i}$. For counters $n=(n_{ij})$ in $\{0,\ldots,F\}^{r\times2}$, indexed by $1\le i\le r$, $j\in\{0,1\}$, define
\[
 I(n)=\prod_{i,j}c_i^{F-n_{ij}}d_{ij}^{n_{ij}},\qquad
 C_0=I(0)=\prod_i c_i^{2F}.
\]
Every $I(n)$ is a positive integer at most $C_0$ since $d_{ij}<c_i$. We claim that for every integer $b\ge0$ and every integer $P\ge1$ the label $P I(n)U^b$ has a preparation with largest leaf at most $P C_0 Z_*^b$. Induct lexicographically on $(b,I(n))$, uniformly in $P$. When $b=0$ take a leaf.

For $b>0$, if some $\sigma$ satisfies $n_{i,\sigma_i}\ge k_{\sigma i}$ for all $i$, subtract these counts in the selected positions to obtain $l$. The exchange identity gives
\[
 I(n)U=I(l)Z_\sigma,\qquad
 P I(n)U^b=(P Z_\sigma) I(l) U^{b-1}.
\]
This is the same root label. Apply induction with $b-1$ and $P Z_\sigma$. No edge is added, and the leaf bound follows from $Z_\sigma\le Z_*$.

Otherwise some $i$ has both counters strictly below $F$, since a full counter in every row would give a fitting selection. For $j=0,1$ increment its $j$-th counter separately. Then
\[
        I(n+e_{ij})=(I(n)/c_i)d_{ij}<I(n),
\]
where $e_{ij}$ is the unit array at $(i,j)$ and $c_i\mid I(n)$ by the available powers of $c_i$. Both subtrees exist by induction with the same $P,b$ and leaf bound. Their roots and the required parent are the given triple scaled by the positive integer $P U^b I(n)/c_i$. Join both subtrees.

Starting at $n=0$, $P=1$, $b=B$, this gives a finite tree with root $C_0 U^B$ and largest leaf at most $C_0 Z_*^B$. Each path uses at most $B$ exchanges and $2rF+BrF$ joins, since a join raises the counter sum by one and each exchange lowers it by at most $rF$. Even scaling every label by $\prod_i c_i$ gives the same bounds with $C=\prod_i c_i^{2F+1}$ in place of $C_0$. Taking $B$ so large that $B(\ep\log U-\log Z_*)>(1-\ep)\log C$ contradicts the assumed leaf bound. Thus some selection succeeds, proving the pricing principle. \hfill$\square$

\topic{3}{Reductions}{The finite arithmetic criterion}
For integers $k\ge0$ and $T\ge1$ let
\[
 \PP_k=\{p\text{ prime}\mid p\equiv1\bmod4,\ k\le\log p<k+1\},\qquad
 \mathcal P_{\le 2T}=\bigcup_{k=0}^{2T}\PP_k .
\]
Fix $0<\ep<1/2$ and set
\[
 \delta=\ep^2/10000,\qquad \lambda=\ep^2/32,\qquad
 H=\ep^2T/16=2\lambda T .
\]
In particular $0<\delta<\min(10^{-4},\ep/20)$. We isolate the arithmetic assertion needed to contradict Section 2. The choices of $T$ and the base bin $b$ precede the choice of any prices.

\sub{Statement of the criterion}
For each such $\ep$ there must exist integers $T\ge1$ and $0\le b\le2T$ with $H\ge2$, $\PP_b\ne\varnothing$ and
\[
        \log p\le T,\qquad \ep\log p-(\log p)^2/T\ge2H
                       \qquad(p\in\PP_b).
\]
For these same $T,b$ take any integer $s\in[\lambda T,T]$ with $\PP_s\ne\varnothing$, any set $\A\subseteq\PP_s$ and any forbidden set $\B\subseteq\mathcal P_{\le 2T}$ satisfying
\[
 |\A|\ge\delta|\PP_s|,\qquad
 |\B\cap\PP_k|\le\delta|\PP_k|\quad(0\le k\le2T).
\]
The latter convention includes empty bins. Only the intersection of a forbidden set with $\mathcal P_{\le 2T}$ matters. For every such $s,\A,\B$ we require the following simultaneous witnesses.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=5pt]
\item There are Gaussian integers $\pi_1,\ldots,\pi_4$ with $|\pi_j|^2\in\A$ and positive integers $m,n,t,d$ with
\[
       m+in=\pi_1\pi_2\overline{\pi_3\pi_4},\qquad n=td<m .
\]
A rational prime norm forces irreducibility by multiplicativity of the norm, hence primality in the Euclidean ring $\Z[i]$ (see Section 10).

\item Each of $m,d,m-n,m+n$ is a product of two primes in $\mathcal P_{\le 2T}\setminus\B$. There is a common real $w_*\ge0$ such that $(\log p-s)^2\le w_*^2$ for all eight factors. All prime factors and norms are counted with multiplicity.

\item Define
\[
        c=m^2+n^2,\qquad a=(m-n)(m+n),\qquad b'=2tmd .
\]
Require $c\le e^{6T}$ and, for both $(\ell,r)=(a,1),(b',2t)$, require
\[
              2s(\log c-\log\ell)+(2s-T)\log r>4w_*^2 .
\]
\end{enumerate}

Since $b'=2mn$, the identity $a^2+(b')^2=c^2$ holds. In particular, $a$ and $b'$ are both positive. The radius $w_*$ can always be reduced to the largest of the eight deviations $|\log p-s|$. In Sections 9--19 the construction will give a bound for it depending only on $\ep$.

\sub{Selecting a dense bin of expensive primes}
Assume the criterion and a polynomial ceiling, and fix $\ep$ as in Section 2. Choose $T,b$ by the criterion. Apply the pricing principle to \emph{all} positive integer Pythagorean triples with hypotenuse at most $e^{6T}$ and to
\[
             X=\prod_{p\in\PP_b}p .
\]
The list is finite since each leg is smaller than the hypotenuse. For the resulting single function $f$ define $g(p)=f(p)-(\log p)^2/T$ on primes. For each $p\in\PP_b$,
\[
             f(p)+H\le\ep\log p+T\ind_{\{g(p)\ge H\}} .
\]
Indeed, when $g(p)<H$ the left side is less than $(\log p)^2/T+2H\le\ep\log p$. Otherwise use $f(p)\le\log p\le T$ and $\ep\log p\ge 2H$. Summing and using $f(X)\ge\ep\log X$ gives
\[
       |\{p\in\PP_b\mid g(p)\ge H\}|
            \ \ge\ (H/T)|\PP_b|\ \ge\ \delta|\PP_b| .
\]

For each nonempty bin $\PP_k$ with $0\le k\le2T$ take the $\lceil\delta|\PP_k|\rceil$-th largest value of $g$ there, counting ties. Let $M$ be the maximum of these values and let $s$ attain it. The base bin shows $M\ge H$. Put
\[
 \A=\{p\in\PP_s\mid g(p)\ge M\},\qquad
 \B=\{p\in\mathcal P_{\le 2T}\mid g(p)>M\}.
\]
In the attaining bin $|\A|\ge\delta|\PP_s|$. In every nonempty bin at most $\lceil\delta|\PP_k|\rceil-1$ primes have $g(p)>M$. Thus $\B$ satisfies the forbidden-set condition. For any $p\in\A$ we have
\[
 H\le g(p)\le\log p-(\log p)^2/T .
\]
Hence $H\le\log p<T$ and $s>\log p-1\ge H-1\ge\lambda T$, using $H\ge2$. Also $s<T$. These are admissible inputs to the criterion, selected after fixing $f$.

\sub{Comparing both legs to the same hypotenuse}
Take the simultaneous witnesses. The completely additive function $J(u)=Tf(u)-2s\log u$ satisfies
\[
              J(p)=Tg(p)-s^2+(\log p-s)^2 .
\]
By multiplicativity of the Gaussian norm, $c=\prod_{j=1}^4|\pi_j|^2$ is a product of four primes from $\A$. For each pair $(\ell,r)$ in (iii), $\ell/r$ is a product of four primes in the indicated bins outside $\B$. This gives
\[
 J(c)\ge4(TM-s^2),\qquad J(\ell/r)\le4(TM-s^2+w_*^2).
\]
Factoring $r$ gives $f(r)\le\log r$ even when some prime prices are negative. Therefore $J(r)\le(T-2s)\log r$, and
\[
 T\bigl(f(c)-f(\ell)\bigr)
 \ \ge\ 2s(\log c-\log\ell)+(2s-T)\log r-4w_*^2>0 .
\]
Both legs have strictly smaller price than $c$, contradicting the pricing inequality for this triple. This proves that the arithmetic criterion rules out every polynomial ceiling. \hfill$\square$

\topic{4}{Uniformity}{Restricted semiprimes on windows}
Fix $\xi>0$. For a positive integer $s$ put
\[
\begin{aligned}
 Q&=s+2,\qquad Y=e^s,\qquad z=\exp(s^{1/10}),\qquad
 W=\prod_{\ell\le z,\ \ell\ {\rm prime}}\ell,\\
 w&=2+\log 2-\log\bigl((1-e^{-\min(\xi,1)})/2\bigr),\\
 N&=\left\lceil\exp(2(s+w+1)+2)\right\rceil,\qquad L=2N+1.
\end{aligned}
\]
Write $[N]=\{1,\ldots,N\}$. For an integer $k\ge0$ with $|k-s|\le w+1$
let $I=[e^{2k},e^{2k+2})\cap\Z\subseteq[N]$.
Take any subset $P$ of the primes $p\equiv1\pmod4$ satisfying
$k-1\le\log p<k+2$. Define
\[
 F_P(n)=\sum_{\substack{pq=n,\ p\in P\\ q\ {\rm prime},\ q\le N}}\log p\log q,
 \qquad M_P=\sum_{p\in P}\frac{\log p}{p},\qquad
 \siev(n)=\frac W{\varphi(W)}\ind_{(n,W)=1}.
\]
The discrepancy $D=\ind_I(F_P-M_P\siev)$ is extended by zero outside $I$.
Each ordered factorization is counted once, including $p=q$.

For $p\in P$ and real $u>0$ with $e^{2k}\le pu<e^{2k+2}$ we have
$e^{k-2}<u<e^{k+3}$. Thus both $p$ and $u$ lie in
$[c_\xi Y,C_\xi Y]$, where
\[
 c_\xi=e^{-w-3},\qquad C_\xi=e^{w+4}.
\]
In particular $N\asymp_\xi Y^2$, and $q\le N$ holds automatically on $I$.
Unique factorization gives at most two ordered prime pairs for each integer.
Counting all integers in the range of $p$ gives the first-prime
bounds below. For the sieve weight we use Mertens' product estimate
as derived in Section 9 (see also [\paperref{6}, (1.1)]). Thus
\[
 \sup_I F_P\ll_\xi Q^2,\qquad
 \sum_{p\in P}\log p\ll_\xi YQ,\qquad
 M_P\ll_\xi Q,\qquad W/\varphi(W)\ll \log z.
\]
Consequently $F_P$, $M_P\siev$ and $|D|$ are each at most $Q^{64}$ on $I$
for all sufficiently large $s$, uniformly in $k,P$.

\sub{The window estimate}
For real $f$ on $G=\Z/L\Z$ put $\Delta_h f(x)=f(x)f(x+h)$ and
\[
 C_d(f)=\E_{x,h_1,\ldots,h_d\in G}
                 \Delta_{h_d}\cdots\Delta_{h_1}f(x),
 \qquad C_0(f)=\E_{x\in G}f(x),
\]
with uniform averages. View $D$ on $G$ by using its values on $[N]$
and zero on all other residues. For a fixed positive integer $j$, fixed
$\xi>0$, integer $d\ge2$ and $A>0$, we claim that there are arbitrarily
large integers $V$ for which
\[
 V/(128j^2)\le s\le V\quad\Longrightarrow\quad
                    C_d(D)\le Q^{-A} .                         \tag{1}\label{eq1}
\]
This holds simultaneously for all integers $s$ in the window and all
allowed $k,P$. The exponent applies to the cube average itself.
Sections 5--8 prove this claim. Constants and lower thresholds for $s$
may depend on the four fixed parameters.

\sub{Passing to the normalized interval norm}
Let $B_d(N)$ count the tuples $(x,h_1,\ldots,h_d)\in\Z^{d+1}$ such
that $x+\sum_i\omega_i h_i\in[N]$ for all $\omega\in\{0,1\}^d$.
Their reductions modulo $L$ are exactly the cyclic cubes with vertices
in $[N]$, each occurring once. Indeed, lift each vertex to its unique
representative in $[N]$. Differences on parallel oriented edges are
congruent modulo $L$ and lie in $[1-N,N-1]$, so they agree as integers.
The lifted initial vertex and these common differences reconstruct
the entire tuple. This also covers repeated vertices. The same
argument works for every modulus at least $2N+1$, including the
auxiliary modulus $\widetilde N\ge 2^dN$ in [\paperref{2}, Definition 1.1].
Dividing the cyclic cube sum for $D$ by that for $\ind_{[N]}$
therefore gives the same ratio for all these moduli.

In the normalization of [\paperref{4}, p.~1] and [\paperref{5}, Definition 1.1(iii)], the
$2^d$-th power of the interval norm is the integral cube sum divided
by $B_d(N)$. Since $D$ is real, conjugations have no effect. Hence
\[
 C_d(D)=\frac{B_d(N)}{L^{d+1}}\|D\|_{U^d[N]}^{2^d},
 \qquad 0<B_d(N)\le L^{d+1}.
\]
If \eqref{eq1} fails at a sufficiently large $s$, then $Q^{-64}D$ is
$1$-bounded on $[N]$ and
\[
 \|Q^{-64}D\|_{U^d[N]}>Q^{-64-A/2^d}\ge Q^{-(A+64)}.
\]
This supplies the hypothesis for the inverse theorem in Section 7.

\topic{5}{Uniformity}{Separating exceptional zeros}
Call a positive parameter \emph{controlled} if it is bounded by
$\exp((\log\log N)^b)$ for some fixed $b\ge1$ and all sufficiently
large $s$, uniformly in $k,P$. Since $\log\log N=\log s+O_\xi(1)$,
finite products of controlled quantities, even raised to powers
$(\log\log N)^{O(1)}$, remain controlled. Any such loss can be
absorbed in $\exp(c s^{1/10})$ for every fixed $c>0$.

\sub{The progression theorem at the second factor}
Use the same integer $M=\lceil C_\xi Y\rceil$ for every $p\in P$ and put
\[
 z'=\exp((\log M)^{1/10}),\qquad
 W'=\prod_{\ell<z',\ \ell\ {\rm prime}}\ell,\qquad
 \lambda'(u)=\frac{W'}{\varphi(W')}\ind_{(u,W')=1}.
\]
Here $z'>z$. The parameter denoted by $Q$ in [\paperref{5}, (1.1)] is $z'$ at
scale $M$, and [\paperref{5}, p.~3] uses the strict prime cutoff in $W'$.
By [\paperref{5}, Definition 2.1(i)--(ii)], for a sufficiently small fixed
$c_0>0$ the exceptional case occurs if a primitive real Dirichlet
character $\chi$ of conductor $q_\chi<z'$ has a real zero $\beta$ with
\[
 L(\beta,\chi)=0,\qquad 1-c_0/\log z'<\beta<1.
\]
The pair is unique if it exists. Write $\Lambda_*(u)=\lambda'(u)$
in the absence of such a pair and
$\Lambda_*(u)=\lambda'(u)(1-\chi(u)u^{\beta-1})$ otherwise.
For the von Mangoldt function $\Lambda$, Tao and Ter\"av\"ainen
[\paperref{5}, Proposition 2.2, (2.5)] give
\[
 \left|\sum_{u\in E}\bigl(\Lambda(u)-\Lambda_*(u)\bigr)\right|
 \ll M\exp\bigl(-c(\log M)^{1/10}\bigr)
\]
for every arithmetic progression $E\subseteq[M]$. This absolute
error is uniform in both the common difference and the length.

\sub{Choosing arbitrarily late windows}
Index all pairs $i=(\chi_i,\beta_i)$ of a primitive real Dirichlet
character and a real zero in $(1/2,1)$ of its $L$-function. Put
$u_i=\log q_{\chi_i}$ and $v_i=1-\beta_i>0$. For all sufficiently
large real $r$ there is at most one pair with
\[
 u_i\le r,\qquad v_i r\le c_*,
\]
where $0<c_*<c_0/2$ is fixed. Indeed, apply the Landau--Page
uniqueness theorem recalled in [\paperref{5}, Definition 2.1(i)] with cutoff
$\exp(2r)$. Both inequalities are strict at this cutoff. Equivalently one can use the parameter of [\paperref{5}] at integer scale $\lceil\exp((2r)^{10})\rceil$, whose logarithmic cutoff is $2r+o(1)$. The strict margin $2c_*<c_0$ suffices in either case.

Call $i$ bad at a positive integer $n$ if
\[
                  u_i\le2n^3,\qquad v_i n^{10}\le1.
\]
Any two indices bad at $n$ or $n+1$ satisfy the same uniqueness test
at $r=2(n+1)^3$, since $2(n+1)^3/n^{10}\le16/n^7<c_*$ for large $n$.
If every sufficiently large integer had a bad index, induction would
force a fixed index to be bad forever, contradicting $v_i>0$.
We may therefore take arbitrarily large $V=n^{30}$ with no bad
index at $n$.

For each such $V$ and every $s\in[V/(128j^2),V]$,
\[
 \log z'=(s+O_\xi(1))^{1/10}\le 2V^{1/10}=2n^3
\]
once $V$ is sufficiently large. Any exceptional pair at scale $M$
has $\beta>1/2$ and hence satisfies $1-\beta>n^{-10}=V^{-1/3}$.
For $c_\xi Y\le u\le C_\xi Y$ we have
$\log u\ge s-w-3\ge s/2\ge V/(256j^2)$, whence
\[
 u^{\beta-1}\le \exp\bigl(-V^{2/3}/(256j^2)\bigr).
\]
Mertens' estimate gives $\lambda'(u)\ll\log z'\ll_\xi Q$.
Thus the total absolute correction on this whole range is
$O_\xi(YQ\exp(-V^{2/3}/(256j^2)))$.

\sub{Removing prime powers}
The contribution of higher prime powers to $\sum_{u\le M}\Lambda(u)$
is at most
\[
 (\log M)\sum_{2\le \nu\le\log M/\log 2} M^{1/\nu}
 \ll \sqrt M(\log M)^2.
\]
Combining these estimates and decreasing $c>0$ if necessary gives,
for every progression $E\subseteq[c_\xi Y,C_\xi Y]\cap\Z$,
\[
 \sum_{\substack{q\in E\\ q\ {\rm prime}}}\log q
   =\sum_{u\in E}\lambda'(u)+O_{j,\xi}\bigl(Y e^{-c s^{1/10}}\bigr).
\]
The endpoints and residue class of $E$ may depend on $p$. We use
this estimate only on the windows just selected.

\topic{6}{Uniformity}{Progressions and the sieve model}
On the windows of Section 5 we have, uniformly for every arithmetic
progression $J\subseteq[N]$,
\[
             \left|\sum_{n\in J}D(n)\right|
                 \ll_{j,\xi} N e^{-c s^{1/10}} .                \tag{2}\label{eq2}
\]
In particular this covers every controlled common difference. We
first evaluate the two sieve weights on a residue class, then compare
their main terms after summing over the first prime.

\sub{A common truncation estimate}
Take $(W_0,X_0)=(W,N)$ or $(W',M)$ and set
\[
 \rho_0=\frac{W_0}{\varphi(W_0)},\quad
 J_0=\lfloor s^{1/4}\rfloor,\quad
 T_{W_0}(n)=\sum_{\substack{d'\mid W_0,\ d'\mid n\\ \omega(d')\le J_0}}\mu(d').
\]
Here $\mu$ is the M\"obius function and $\omega$ counts distinct
prime factors. The adjacent Bonferroni bounds give
\[
 \bigl|\ind_{(n,W_0)=1}-T_{W_0}(n)\bigr|
 \le \sum_{\substack{d'\mid W_0,\ d'\mid n\\ \omega(d')=J_0+1}}1 .
\]
Writing $S=\sum_{\ell\mid W_0,\ \ell\ {\rm prime}}1/\ell$ and
$t=J_0+1$, the sum of this error over $1\le n\le X_0$ is at most
\[
 X_0\sum_{\substack{d'\mid W_0\\\omega(d')=t}}\frac1{d'}
 \le X_0\frac{S^t}{t!}
 \le X_0(eS/t)^t\ll_\xi X_0 e^{-c s^{1/4}\log s}.
\]
Indeed $S\ll 1+\log\log z'\ll_\xi\log s$ by Mertens' estimate.
The bound persists after multiplication by $\rho_0\ll_\xi Q$
or any fixed power of $Q$, with a smaller $c$. The absolute tail
of the reciprocal divisor expansion beyond $J_0$ is at most
$\sum_{m\ge t} S^m/m!\le 2S^t/t!$ for large $s$.

\sub{Evaluation on a residue class}
Let $1\le a<z$ be an integer, $(r,a)=1$, and let $\mathcal H$
be a real interval in $[1,X_0]$ of length $H$, with either endpoint
convention. For $n\equiv r\pmod a$ only divisors $d'$ coprime to
$a$ can contribute to $T_{W_0}(n)$. For each such divisor the Chinese
remainder theorem gives $H/(ad')+O(1)$ multiples in this class.
There are at most $(z')^{J_0}=\exp(O_\xi(s^{7/20}))$ retained
divisors, since each is an integer bounded by that quantity. Thus
the total rounding error after normalization is
$\ll_\xi Q\exp(O_\xi(s^{7/20}))\ll_\xi X_0e^{-c s^{1/4}\log s}$,
using $\log X_0\ge s$. Completing the divisor sum with the tail
bound gives
\[
 \begin{aligned}
 \sum_{\substack{n\in\mathcal H\cap\Z\\ n\equiv r\pmod a}}
        \rho_0\ind_{(n,W_0)=1}
 &=\frac{\rho_0 H}{a}
   \prod_{\substack{\ell\mid W_0,\ \ell\ {\rm prime}\\ \ell\nmid a}}
           (1-1/\ell)
      +O_\xi\bigl(X_0e^{-c s^{1/4}\log s}\bigr)\\
 &=\frac H{\varphi(a)}+O_\xi\bigl(X_0e^{-c s^{1/4}\log s}\bigr).
 \end{aligned}
\]
Every prime dividing $a$ divides both $W$ and $W'$, so the remaining
factor is $\prod_{\ell\mid a,\ \ell\ {\rm prime}}(1-1/\ell)^{-1}
=a/\varphi(a)$, also for nonsquarefree $a$.
A nonunit class has sieve weight zero throughout.

\sub{Comparison on progressions}
If the positive difference $a$ of $J$ is at least $z$, the pointwise
bound gives $Q^{64}(N/a+1)\ll N e^{-c s^{1/10}}$ for the left
side of \eqref{eq2}. For $a<z$ discard the empty intersection case and write
$J\cap I$ as the residue $r\bmod a$ in the closed real interval
$\mathcal H$ from its first to its last point. Let $H$ be its
length. Singletons are allowed. If $(r,a)>1$, the sieve term
vanishes and every product $pq$ counted on $I$ has both prime factors
larger than $a$, so the prime term also vanishes.

Suppose $(r,a)=1$. For each $p\in P$ the possible integers $q$
lie in the interval $\mathcal H/p$ of length $H/p$ in the unit
class $rp^{-1}\bmod a$, with no congruence restriction for $a=1$.
The entire interval lies in $[c_\xi Y,C_\xi Y]$. Applying Section 5
and then the residue calculation with $(W',M)$ gives
\[
 \sum_{\substack{q\ {\rm prime}\\pq\in J\cap I}}\log q
       =\frac{H}{p\varphi(a)}+O_{j,\xi}(Y e^{-c s^{1/10}}).
\]
Multiplying by $\log p$ and summing, we get
\[
 \sum_{n\in J\cap I}F_P(n)
    =\frac{H M_P}{\varphi(a)}+O_{j,\xi}(N e^{-c s^{1/10}}),
\]
since $\sum_{p\in P}\log p\ll_\xi YQ$ and $Y^2\asymp_\xi N$.
Here and below we may decrease $c$ to absorb fixed powers of $Q$.
The residue calculation with $(W,N)$, multiplied by $M_P\ll_\xi Q$,
gives the same main term for $M_P\siev$, proving \eqref{eq2}.

\sub{The Type I coefficients}
Define arithmetic functions on the positive integers by
\[
 \alpha(u)=M_P\frac W{\varphi(W)}
        \mu(u)\ind_{u\mid W,\ \omega(u)\le J_0},\qquad \beta(v)=1 .
\]
For Dirichlet convolution, $(\alpha*\beta)(n)=\sum_{u\mid n}\alpha(u)$.
The preceding truncation gives
\[
 \sum_{n\le N}\bigl|M_P\siev(n)-(\alpha*\beta)(n)\bigr|
       \ll_\xi N e^{-c s^{1/4}\log s}.
\]
In particular the same error bound holds after restriction to any
progression in $[N]$ and multiplication by any $1$-bounded test.
On every dyadic scale $X\asymp_\xi N$ used in Section 7 the support
of $\alpha$ is contained in $[1,z^{J_0}]\subseteq[1,X^{1/3}]$
for large $s$. Since $|\alpha(u)|\ll_\xi Q^2$, we have
\[
 \sum_{u\le U}|\alpha(u)|^2\ll_\xi Q^4 U\qquad(U\ge1).
\]
The constant function $\beta$ has total variation norm one at
modulus one. These are the conditions of [\paperref{4}, Definition 4.1(i)]
for a Type I sum with cutoff $X^{1/3}$ and $0<\eta\le Q^{-6}$
once $s$ is large. The restriction to $I$ will be imposed on the progression
of summation.

\topic{7}{Uniformity}{From a large cube to a bilinear sum}
Suppose \eqref{eq1} fails for an allowed $s$ in a sufficiently late window from Section 5. Apply the inverse
theorem of Leng, Sah and Sawhney [\paperref{2}, Theorem 1.2] in the normalized
form [\paperref{4}, Lemma 3.9] to $Q^{-64}D$ on $[1,N]$. Section 4 verifies
the unit bound and the norm hypothesis with
$\delta=Q^{-(A+64)}\in(0,1/2)$. We obtain, initially with $J=[1,N]$,
\[
 \left|\sum_{n\in J}D(n)F(g(n)\Gamma)\right|\ge N/R .        \tag{3}\label{eq3}
\]
Here $J$ is an arithmetic progression, $|F|\le1$, and $g\colon\Z\to G$
is polynomial on a filtered nilmanifold $G/\Gamma$ of degree at most
$d-1$. We use $G$ locally for this Lie group. The dimension is bounded
by an integer $D_0$ with $2\le D_0\le(\log\log N)^{O_{d,A}(1)}$.
The complexity, Lipschitz norm and reciprocal correlation loss are
bounded by a controlled $R\ge2$. Indeed the inverse theorem bounds
these by $\exp((\log(2/\delta))^{O_d(1)})$ and
$\log Q\asymp\log\log N$.

\sub{Conventions and losses}
Use [\paperref{4}, Definitions 3.1--3.7] and the right-invariant Mal'cev metric
of [\paperref{2}, Definition 3.4]. The group $G$ is connected, simply connected and
nilpotent, with discrete cocompact subgroup $\Gamma$. The filtration $G=G_0=G_1\supseteq\cdots\supseteq G_d=\{1\}$ by closed connected subgroups, each with cocompact lattice $\Gamma\cap G_i$,
satisfies $[G_i,G_j]\subseteq G_{i+j}$, with trivial subsequent terms.
Polynomiality means that every $i$-fold difference, formed using
$g(n+t)g(n)^{-1}$, lies in $G_i$. The step $h$ is the last nontrivial
index of the lower central series $G^{(1)}=G$,
$G^{(i+1)}=[G,G^{(i)}]$, with step zero for the trivial group.
Thus $h\le d-1$. In the adapted Mal'cev basis the lattice has integral
coordinates of the second kind, the filtration terms correspond to
terminal blocks, and complexity bounds the heights of the rational
structure constants. The Lipschitz norm includes the supremum norm.

We keep $D_0$ fixed throughout the descent. For controlled $U\ge2$,
the bound $U^{(D_0+2)^{O_d(1)}}$ is controlled, since taking logarithms
multiplies $\log U$ by at most a fixed power of $\log\log N$.
We may therefore enlarge $R$ by a bounded number of such operations.
Every $J\subseteq[1,N]$ in \eqref{eq3} has at least $N/(RQ^{64})$ elements by
the pointwise bounds. In particular its difference is at most
$2RQ^{64}$ for large $s$. At step zero the test is constant, and
\eqref{eq3} contradicts \eqref{eq2} since $\log R=o(s^{1/10})$.

\sub{Reduction to a vertical frequency}
For $h\ge1$, apply [\paperref{4}, Lemma 3.10] with its parameter $k$ set equal to $d$,
step $h$, dimension bound $D_0$ and complexity bound $R$. Use the
unit-bounded function $\ind_JD/Q^{64}$ on the full interval $[1,N]$
and $\rho=(RQ^{64})^{-1}\le1/2$. The normalized correlation is at least
$\rho$. The lemma gives a quotient with dimension and degree no larger
than our bounds and with complexity and Lipschitz norm at most
$U\le(R/\rho)^{D_0^{O_d(1)}}$. The new test is unit-bounded and
the correlation is at least $\rho/U$. Undoing the normalization gives
\eqref{eq3} on the same $J$ with $R$ replaced by $RU$.

In the zero-frequency case the quotient has smaller step and we restart
from \eqref{eq3}. Otherwise, writing $G,\Gamma,g,F$ for the new data, the step
is $h$, $\dim G^{(h)}=1$, and
\[
 F(ux)=e(\nu(u))F(x)\quad(u\in G^{(h)},\ x\in G/\Gamma),
 \qquad e(t)=\exp(2\pi i t).
\]
Here $\nu\colon G^{(h)}\to\R$ is a nonzero continuous homomorphism integral
on $G^{(h)}\cap\Gamma$. Its size in [\paperref{4}, Definition 3.5] is at most $U$.

\sub{Two correlations on one progression}
Intersect $J$ with $I$ and partition by $(X,2X]$ with $X$ an integral
power of two. Since $I$ lies at scale $N$ up to constants depending on
$\xi$, only $O_\xi(1)$ such intervals occur and $X\asymp_\xi N$.
One resulting progression $P_0$ retains correlation at least $X/R$
after a constant enlargement of $R$.

On $P_0$ write $D$ as the sum of the prime convolutions below minus
the Type I convolution $\alpha*1$ of Section 6, with total absolute
error $O_\xi(N\exp(-c s^{1/4}\log s))=o(X/R)$. Split the first
prime by $(A_0,2A_0]$ with $A_0$ an integral power of two. There are
$O_\xi(1)$ scales, each $A_0\asymp_\xi\sqrt X$. The corresponding
convolution is $\alpha_{A_0}*\beta_{\rm II}$, where
\[
 \alpha_{A_0}(u)=\ind_{u\in P\cap(A_0,2A_0]}\log u,\qquad
 \beta_{\rm II}(v)=\ind_{v\ {\rm prime},\ v\le N}\log v .
\]
All coefficients are defined on the positive integers. The restriction
to $P_0$ is imposed in the sums. For $\eta=(R\log N)^{-10}$ the
triangle inequality gives a component $f$ such that
\[
 \left|\sum_{n\in P_0}f(n)F(g(n)\Gamma)\right|\ge\eta X,\qquad
 \left|\sum_{n\in P_0}D(n)F(g(n)\Gamma)\right|\ge X/R\ge\eta X.
\]
Indeed the number of components is bounded independently of $s$ and
$\eta R=o(1)$.

We check [\paperref{4}, Definition 4.1]. For $\alpha'=\alpha$ or $\alpha_{A_0}$
and every $V'\ge1$, the coefficient bounds give
$\sum_{u\le V'}|\alpha'(u)|^2\le c_1(\xi) Q^4 V'\le\eta^{-1}V'$
for a suitable $c_1(\xi)$. For Type I the support is contained
in $[1,X^{1/3}]$ and the constant second coefficient has variation norm
one for modulus one. For Type II the first coefficient is supported on
$(A_0,2A_0]$ and $\sum_{v\le V'}|\beta_{\rm II}(v)|^4\le(\log N)^4V'
\le\eta^{-2}V'$. In particular all prefix bounds are global.
The starred sum in [\paperref{4}] is the supremum over arithmetic subprogressions,
so the first correlation also gives the required maximal bound on
$(X,2X]$.

We use the preceding correlations with $H=X$, an integer, and
$0<\eta<\min(1/10,1/\log X)$. The reciprocal of $\eta$ is controlled.

\sub{Abelian Type II}
Suppose $f$ is Type II and $h=1$. Now $G=G^{(1)}$ is one-dimensional.
Taking $x=\Gamma$ in the vertical identity gives
$F(g(n)\Gamma)=c\,e(p(n))$ with $c=F(\Gamma)$ and $p=\nu\circ g$.
Every $d$-fold additive difference of $p$ vanishes, so the binomial
expansion by forward differences gives a real polynomial of degree at
most $d-1$ on $\Z$. Both correlations persist upon removing $c$ since
$0<|c|\le1$.

In [\paperref{4}, Lemma 6.7] use degree $d-1$, threshold $\eta$, phase $p$, the
selected Type II function $f$, and the arithmetic function $D$ (zero
off $I$) on the progression $P_0$. Write $C=C_{d-1}$ for its constant
and set
\[
 A^-_{\rm II}=A_0,\quad A^+_{\rm II}=2A_0,\qquad T_0=2C\eta^{-C}.
\]
Condition (6.32) of [\paperref{4}] holds because
$C\eta^{-C}\max(2A_0,X/A_0)=o(X)$. The two correlations give
(6.33)--(6.34). Since $X/H=1$, condition (6.35) applies only if
$T_0\le |T|\le C\eta^{-C}$, an empty range. By (6.36) there is a
subprogression $P'\subseteq P_0$ of difference at most
$C\eta^{-C}$ times that of $P_0$ with
\[
 \left|\sum_{n\in P'}D(n)\right|\ge X\eta^C/(1+T_0).
\]
The difference of $P_0$ is controlled by its $D$-correlation, as for
\eqref{eq3}. This contradicts \eqref{eq2}, since $X\asymp_\xi N$ and
$(1+T_0)\eta^{-C}$ is controlled.

\topic{8}{Uniformity}{Descent in nilpotency step}
\sub{Factorization for all remaining cases}
Take dimension bound $D_0$ and complexity bound $R$ in [\paperref{4}], with
$R$ also bounding the Lipschitz norm and the frequency size. Thus
$|\nu|\le R/\eta$. For Type I use [\paperref{4}, Proposition 4.3] with its $k$ set to $d$,
step $h$ and cutoff $X^{1/3}$. For Type II with $2\le h\le d-1$
use [\paperref{4}, Proposition 5.2] with degree bound $d-1$, step $h$ and
first scale $A_0\in[1,X]\cap\Z$. The starred correlation on
$(X,2X]$ required by both propositions is at least $\eta H$ by
Section 7. Their respective loss parameters are
\[
 (R\log X/\eta)^{D_0^{C_0(d)}},\qquad
 (R/\eta)^{D_0^{C_{d-1,h}}}.
\]
Choose a controlled integer $B$ dominating the applicable loss,
$R$ and $Q^{64}$. The range alternatives are impossible, since
$BX^{1/3}=o(X)$ and $B\max(A_0,X/A_0)=o(X)$.

In either case [\paperref{4}, Definition 3.11] and the proposition give
$g=\epsilon g_*\gamma$ on $(X,2X]$. Here $g_*$ is polynomial in a
connected $B$-rational subgroup $G_*$ of step at most $h-1$, with the
induced filtration. Rationality means that its Lie algebra has a
basis with rational coordinates of height at most $B$ in the ambient
basis. The cosets $\gamma(n)\Gamma$ have a period
$t\le B$, and each $\gamma(n)$ has a positive power of exponent
at most $B$ in $\Gamma$. On this interval,
\[
 d_G(\epsilon(n),1)\le B,\qquad
 d_G(\epsilon(n),\epsilon(n-1))\le B/X .
\]

\sub{Keeping the discrepancy in the descent}
Partition $(X,2X]$ into consecutive blocks of at most
$\lfloor X/(100B^4)\rfloor$ integers, using full blocks except
possibly the last. Intersect with $P_0$ and the classes modulo $t$.
Since $X/B^4\to\infty$, this gives $O(B^5)$ progressions. On each
nonempty piece choose $n_0$ in the piece and freeze $\epsilon$ at
$\epsilon_0=\epsilon(n_0)$. The coset of $\gamma$ is fixed there.
By right invariance and the quotient metric this changes the test
pointwise by at most
\[
 B\,d_G(\epsilon(n),\epsilon_0)
 \le B^2|n-n_0|/X\le 1/(100B^2).
\]
Since $|D|\le B$, the total weighted error is at most $X/(100B)$.
The original $D$-correlation is at least $X/R\ge X/B$.
Thus for some piece $J'$ and any representative
$\gamma_0\in\gamma(n_0)\Gamma$,
\[
 \left|\sum_{n\in J'}D(n)
       F(\epsilon_0g_*(n)\gamma_0\Gamma)\right|\gg X/B^6 .
\]

Set $K=\gamma_0^{-1}G_*\gamma_0$, $\Gamma_K=K\cap\Gamma$ and
$a=\epsilon_0\gamma_0$. Use the sequence and test
\[
 g_K(n)=\gamma_0^{-1}g_*(n)\gamma_0,\qquad
 F_K(x\Gamma_K)=F(ax\Gamma)\quad (x\in K).
\]
Since $\Gamma_K\subseteq\Gamma$, the test is well defined and
unit-bounded. The identity $ag_K(n)=\epsilon_0g_*(n)\gamma_0$ gives
exactly the displayed correlation. Since each $G_i$ is normal by the commutator
relations, conjugation carries $G_*\cap G_i$ to $K\cap G_i$. Hence
$g_K$ is polynomial for the induced filtration. The step of $K$ is at
most $h-1$, with dimension and degree still bounded by $D_0$ and $d-1$.

\sub{Quantitative bounds on the new test}
We give details of the change of nilmanifold used in [\paperref{4}, pp.~47--49].
In this calculation a bounded quantity has magnitude at most
$B^{(D_0+2)^{O_d(1)}}$. Write $\psi$ for Mal'cev coordinates of the
second kind. Thus, in the basis $X_1,\ldots,X_m$,
\[
 \psi\bigl(\exp(t_1 X_1)\cdots\exp(t_m X_m)\bigr)=(t_1,\ldots,t_m).
\]
The height of a rational is the maximum of the absolute numerator
and denominator in reduced form. In the adapted basis the commutator relations give the nesting
condition of [\paperref{3}, Appendix B], with at most $d$ layers including the
terminal trivial group. By [\paperref{3}, Lemmas B.1--B.2], conversion between
$\psi$ and Lie algebra coordinates, multiplication and inversion are
polynomial of degree $O_d(1)$ with rational coefficients of the stated
height. There are only $(D_0+2)^{O_d(1)}$ coefficients, so clearing
their denominators preserves this form of bound.

Choose $\gamma_0$ with $\|\psi(\gamma_0)\|_\infty\le1$ by
[\paperref{3}, Lemma B.6]. Put $\tau=\gamma(n_0)$ and choose $1\le r\le B$
with $\tau^r\in\Gamma$. Since $\psi(\tau^r)$ is integral,
$\log\tau=r^{-1}\log(\tau^r)$ has bounded denominators by coordinate
conversion. Converting back and multiplying on the right by a lattice
element yields the same type of denominator bound for $\psi(\gamma_0)$.
Its size bound therefore gives bounded height. This argument uses
only the single value $\tau$. By nilpotence, the differential of
conjugation by $\gamma_0^{-1}$ is
\[
 \operatorname{Ad}(\gamma_0^{-1})
   =\sum_{i=0}^{d-1}\frac{(-\operatorname{ad}(\log\gamma_0))^i}{i!},
 \qquad \operatorname{ad}(Z)Y=[Z,Y].
\]
The structure constants and the coordinates of $\log\gamma_0$
have bounded height, so the image of the rational Lie algebra
basis of $G_*$ gives the same type of rationality bound for $K$.

By [\paperref{3}, Lemma B.12] we obtain a Mal'cev basis of $K/\Gamma_K$
adapted to $K\cap G_i$ with coefficients of bounded height in the
ambient basis. Expressing brackets in this basis by Cramer's rule on a nonsingular square minor
gives the same form of complexity bound. Indeed after clearing at
most $O(D_0^2)$ denominators per system, determinants of order
$m\le D_0$ cost at most $m!$ times the $m$th power of the largest
entry in absolute value.

\sub{The metric on the subgroup}
The coordinates $\psi(a)$ are bounded by [\paperref{3}, Lemmas B.2--B.3] and
$d_G(\epsilon_0,1)\le B$. For $x,y\in K$ with $d_K(x,y)\le1$, set
$z_0=xy^{-1}$. Right invariance and [\paperref{3}, Lemma B.3] on $K$ give
$\|\psi_K(z_0)\|_\infty\le U d_K(x,y)$ for some $U$ of the stated
size. The map $\psi_K(z_0)\mapsto\psi(a z_0 a^{-1})$ is polynomial
by coordinate conversion, the linear inclusion of Lie algebras and
multiplication. Its degree is $O_d(1)$, its coefficients have bounded
absolute value and its constant term vanishes. Thus, enlarging $U$
within the same bounds and using $d_K(x,y)^i\le d_K(x,y)$ for $i\ge1$,
\[
 d_G(ax,ay)=d_G(a z_0 a^{-1},1)
 \le\|\psi(a z_0 a^{-1})\|_\infty\le U d_K(x,y).
\]
The first inequality uses the one-edge path in [\paperref{2}, Definition 3.4].
For larger distances the difference of the test values is at most two.
Applying the Lipschitz bound for $F$ and taking the infimum over
representatives modulo $\Gamma_K$ proves the required Lipschitz bound
for $F_K$. If $K$ is trivial the test is already constant.

\sub{Closing the descent}
Since $X\asymp_\xi N$, the correlation on $J'$ now restores \eqref{eq3} at
strictly smaller step with controlled $R$. At most $d-1$ descents
are possible, each with a fixed number of the permitted enlargements.
All bounds are uniform in the prime set and in $k$. The contradiction
at step zero, or the earlier abelian contradiction, proves \eqref{eq1}. \hfill$\square$

\topic{9}{Gaussian sieve}{Characters in a sector and a residue class}
Fix $0<\ep<1/2$ and use $\delta,\lambda$ from Section 3. Let $s$ be a sufficiently large positive integer, $Y=e^s$, $Q=s+2$ and $z=\exp(s^{1/10})$. The construction in Sections 9--12 works for every $\A\subseteq\PP_s$ with $|\A|\ge\delta|\PP_s|$. It does not use the estimate \eqref{eq1} until the comparison problem has been formulated.

\sub{Prime estimates used below}
For $a=1,3$ put $\vartheta_a(x)=\sum_{p\le x,\,p\equiv a\bmod 4}\log p$, summing over rational primes. We use
\[
 \vartheta_a(x)=x/2+O(x/\log x).
\]
This follows from Bennett, Martin, O'Bryant and Rechnitzer [\paperref{8}, Theorem 1.2] with modulus $4$ and $(a,4)=1$. Partial summation gives
\[
 \sum_{p\le x}\frac{\log p}{p}\ll\log x,\qquad
 \sum_{\substack{p\le x\\p\equiv a\bmod 4}}\frac1p
       =\tfrac12\log\log x+O(1) \qquad (x\ge3).
\]
Indeed the first estimate follows by integrating $1/u$ against the two prime sums and including $p=2$. For the second use $1/(u\log u)$ against $d\vartheta_a(u)$. The error in the integral after partial summation is $O(1+\int_3^x du/(u\log^2u))$. Thus
\[
 \prod_{\substack{p\le x\\p\equiv a\bmod 4}}(1-1/p)^{-1}
       \asymp (\log x)^{1/2},\qquad
 \prod_{p\le x}(1-1/p)^{-1}\asymp\log x,
\]
by taking logarithms and using $\sum_p p^{-2}<\infty$. The first product estimate also follows from Williams [\paperref{6}, Theorem 1].

\sub{Cells and characters}
Write $G_M=(\Z[i]/M\Z[i])^\times$. For $M=1$ interpret this as a one-element group. A cell consists of a sector $\Omega$ of the annulus $Y\le |u|^2<eY$ and one unit residue class modulo $M$. Here $4\mid M$, the angle interval is half-open in $[0,2\pi)$, and its width $\omega>0$ and $M$ are fixed as $Y$ increases. Give the cell reference mass
\[
 H_\Omega=\frac{\area(\Omega)}{|G_M|\log Y},
 \qquad \area(\Omega)=\tfrac12\omega(e-1)Y .
\]
A character of $G_d$ is evaluated on Gaussian integers by reduction, with value zero on nonunits. For squarefree $d$, the Chinese remainder theorem writes each character as a product of local characters. The notation $\sum_{\chi\bmod d}^{\dagger}$ sums over characters of $G_d$ that are nonprincipal at every prime dividing $d$. For $d=1$ it includes the constant one.

We will use the elementary orthogonality relation on finite abelian groups. For completeness, a character on a subgroup extends across an element of order $k$ modulo that subgroup by assigning it any $k$-th root of the value already assigned to its $k$-th power. The resulting character is well defined by writing the exponent modulo $k$. Adjoining elements in succession shows that there are as many characters as group elements, and that each nonidentity element is detected by a character, starting on its cyclic subgroup. Thus the sum of all characters vanishes away from the identity by multiplication by a detecting character. Likewise the sum of a nonprincipal character over the group is zero by translation.

For any $\C$ consisting of Gaussian primes in the cell whose norms are rational primes, and any cutoff $D_{\rm ch}\ge1$ with $\log D_{\rm ch}=o(\log Y)$, we claim that an absolute $K\ge1$ gives
\[
 |\C|\le K H_\Omega,\qquad
 \sum_{\substack{d\le D_{\rm ch}\\d\ {\rm squarefree}\\(d,M)=1}}
 \ \sum_{\chi\bmod d}^{\dagger}
        \left|\sum_{\pi\in\C}\chi(\pi)\right|^2
       \le K^2 H_\Omega^2 .                                      \tag{4}\label{eq4}
\]
The lower threshold on $Y$ may depend on the fixed cell and cutoff function. The same $K$ works for any finite family of such cells after increasing this threshold.

\sub{Local fractions and a majorant}
In the sieve argument only, write $g(p)$ for the fraction of Gaussian residues modulo a rational prime $p$ that are nonunits. A residue is a unit precisely when its norm is nonzero modulo $p$, by conjugation and multiplicativity of the norm. Let $\chi_4(2)=0$, with $\chi_4(p)=1,-1$ on the classes $1,3\bmod4$, respectively. Then
\[
 1-g(p)=\frac{(p-1)(p-\chi_4(p))}{p^2},\qquad
 \prod_{p\mid M}(1-g(p))=\frac{|G_M|}{M^2}.
\]
For $p=2$ the unit fraction is $1/2$. For odd $p$ the polynomial $x^2+1$ has a root modulo $p$ exactly when $p\equiv1\bmod4$. Necessity follows from the order of a root in $\mathbb F_p^\times$. For sufficiency, pairing inverses gives $(p-1)!\equiv-1\bmod p$ and pairing opposite residues gives $((p-1)/2)!^2\equiv-1\bmod p$ when $p\equiv1\bmod4$. In the split case the ring is $\mathbb F_p\times\mathbb F_p$ with $(p-1)^2$ units. In the other case it is a field of size $p^2$. Each unit modulo $p$ lifts only to units modulo $p^\nu$ since its norm is coprime to $p$. This gives the product formula.

Set $R=Y^{1/100}$. A star restricts to squarefree positive integers at most $R$ coprime to $M$. Extend $g$ and $h(p)=g(p)/(1-g(p))$ multiplicatively on squarefree integers with $g(1)=h(1)=1$. Put $\mathcal H_R=\sum_r^* h(r)$. For real coefficients supported on this set let
\[
 w_{\rm sel}(u)=\left(\sum_{d\mid |u|^2}^{*}\lambda_d\right)^2 .
\]
If $\lambda_1=1$ this weight equals one at every point of $\C$ since $|u|^2$ is prime and exceeds $R$. For $[d,e]=\lcm(d,e)$, divisibility of a norm by $[d,e]$ has density $g([d,e])$ over a complete period, also conditional on the chosen residue class modulo $M$. The Chinese remainder theorem gives this density. The corresponding quadratic form is
\[
 \sum_{d,e}^{*}\lambda_d\lambda_e g([d,e])
   =\sum_r^*\frac1{h(r)}
       \left(\sum_{\substack{d\\ r\mid d}}^*g(d)\lambda_d\right)^2.
\]
Indeed $g([d,e])=g(d)g(e)/g((d,e))$ and
$1/g((d,e))=\prod_{p\mid(d,e)}(1+1/h(p))$.
Set each inner sum to $\mu(r)h(r)/\mathcal H_R$, where $\mu$ is the M\"obius function. Inversion on the divisor-closed support gives
\[
   g(d)\lambda_d
    =\frac{1}{\mathcal H_R}
       \sum_{\substack{r\\d\mid r}}^* \mu(r/d)\mu(r)h(r).
\]
This yields $\lambda_1=1$, $|\lambda_d|\le 1/g(d)\le d^2$ and quadratic form $1/\mathcal H_R$. The last inequality for $\lambda_d$ uses $g(p)\ge p^{-2}$.

\sub{Uniformity in the modulus}
Take $x=R^\alpha$ for an absolute $0<\alpha<1$ to be chosen. Give each divisor $r$ of $\prod_{p\le x,\,p\nmid M}p$ probability proportional to $h(r)$. Its probability of containing a particular prime in this product is $h(p)/(1+h(p))=g(p)$. Thus
\[
 \E\log r=\sum_{\substack{p\le x\\p\nmid M}}g(p)\log p
      \le 2\sum_{p\le x}\frac{\log p}{p}
      \le C\alpha\log R
\]
for an absolute $C$ and large $R$. Choose $\alpha$ with $C\alpha\le1/2$. At least half the mass then lies on $r\le R$, so
\[
 \mathcal H_R\ge\tfrac12\prod_{\substack{p\le x\\p\nmid M}}(1-g(p))^{-1}
 \ge \tfrac12\frac{|G_M|}{M^2}\prod_{p\le x}(1-g(p))^{-1}
 \gg \frac{|G_M|}{M^2}\log Y .
\]
In the full product the split primes supply the square of the product for $1\bmod4$ above. The inert factors $(1-p^{-2})^{-1}$ have bounded product. All constants here are absolute.

\topic{10}{Gaussian sieve}{Orthogonality and the choice of four cells}
\sub{The weighted Gram matrix}
Let $\mathcal X$ index the characters in \eqref{eq4}, with their moduli. Its size is at most $\sum_{d\le D_{\rm ch}}d^2=Y^{o(1)}$ since $|G_d|\le d^2$. On lattice points of the cell use counting measure weighted by $w_{\rm sel}$. Consider the Gram matrix of the functions $\chi$ in this space. We estimate the entries by expanding the square in $w_{\rm sel}$.

For two characters of distinct indices, choose a prime $q$ at which the local characters differ on units, regarding an absent factor there as principal. Such a prime exists by the dagger restriction. It is coprime to $M$. For sieve indices $d,e$, if $q\mid[d,e]$, the divisibility condition forces a nonunit at $q$ and at least one character vanishes. Otherwise the component at $q$ is unrestricted. The product of the first character and the conjugate of the second vanishes on nonunits there and sums to zero on units. Thus every off-diagonal term has complete-period mean zero, including the residue condition modulo $M$.

For the diagonal use $|\chi|\le1$ and $w_{\rm sel}\ge0$ to dominate the sum by the total weight in the cell. Section 9 gives the main term of this latter sum as
\[
 \frac{\area(\Omega)}{M^2\mathcal H_R}\ll H_\Omega.
\]
We justify replacing periodic sums by these means. For any function bounded by one and periodic in both integral coordinates with period $P$, the discrepancy between its sum over $\Omega\cap\Z[i]$ and its complete-period mean times $\area(\Omega)$ is
\[
 O(\sqrt Y\,P+P^2).
\]
Indeed tile the plane by half-open squares of side $P$ at multiples of $P$. Each interior square contains a full residue system. The squares meeting the boundary lie within distance $2P$ of two circular arcs and two radial segments of total length $O(\sqrt Y)$. Covering these curves by $O(1+\sqrt Y/P)$ disks of radius $3P$ bounds the total area of those squares, and each has exactly $P^2$ lattice points. This proof is uniform in the angle interval.

For character moduli $d',e'$ an admissible period of each term before multiplication by $\lambda_d\lambda_e$ is
\[
 P=\lcm(M,d,e,d',e')\le M R^2 D_{\rm ch}^2=Y^{1/50+o(1)}.
\]
For the total weight, each expanded term has the same period bound with $d'=e'=1$. Since $(\sum_d^*|\lambda_d|)^2\ll R^6$, the total error per entry is $O(Y^{29/50+o(1)})$. Multiplying by $|\mathcal X|$ still gives $o(H_\Omega)$ for any fixed positive width and modulus. For a coefficient vector $(b_\chi)$, the sum of all absolute error contributions is therefore bounded by $o(H_\Omega)\sum_\chi|b_\chi|^2$, using $(\sum_\chi|b_\chi|)^2\le|\mathcal X|\sum_\chi|b_\chi|^2$.

Choosing an absolute $K\ge1$ large enough, the total weight is at most $KH_\Omega$ and
\[
 \sum_{u\ {\rm in\ the\ cell}} w_{\rm sel}(u)
       \left|\sum_{\chi\in\mathcal X} b_\chi\chi(u)\right|^2
       \le KH_\Omega\sum_{\chi\in\mathcal X}|b_\chi|^2 .
\]
In particular $|\C|\le KH_\Omega$. By Cauchy--Schwarz the squared absolute value of the corresponding linear combination summed over $\C$ is at most $|\C|KH_\Omega\sum|b_\chi|^2$, since the weight equals one there. Taking the supremum over unit vectors proves \eqref{eq4}.

\sub{Density in all the children of one cell}
Each prime $p\equiv1\bmod4$ is the norm of exactly eight Gaussian primes, counting associates. To see this, $\Z[i]$ has Euclidean division by rounding both coordinates of a quotient, with squared remainder at most half the divisor norm. Hence it has unique factorization. The split quotient modulo $p$ has zero divisors, so $p$ is reducible and the two nonunit factors have norms $p,p$. Writing $p=\pi\bar\pi$, the factors are nonassociate since association with the conjugate would force a coordinate to vanish or the two absolute coordinates to coincide. Both are impossible for odd prime norm. Every element of norm $p$ divides $p$ and each of these two factors has four associates.

The prime estimate in Section 9 gives
\[
 |\PP_s|=\frac{(e-1)Y}{2\log Y}\bigl(1+O(1/\log Y)\bigr)
\]
by subtracting the estimates at $Y,eY$ and using $\log p\in[s,s+1)$ in the bin. Endpoints cost $O(\log Y)$ in the weighted sum. Fix
\[
  \rho=\frac{\delta}{4\pi},\qquad
  w_0\in\N,\quad w_0\ge\max\{11,36K^2/\rho^2\},\qquad
  P_0=\prod_{p\le w_0}p.
\]
For now allow any fixed partition of $[0,2\pi)$ into equal half-open intervals of width $\omega_1$. At level one combine each interval with each unit residue modulo $P_0^2$. Count all Gaussian primes of norm in $\A$ in each cell and call this count divided by $H_\Omega$ its density. For $Y>w_0$ these primes are units modulo $P_0^2$. The sum of the reference masses is $\pi(e-1)Y/\log Y$, and the total count is $8|\A|$. The weighted average density is at least $2\rho$ for large $Y$.

Starting with a cell of density at least $2\rho$, at level $j\ge1$ split the angle into four equal parts and lift the residue from $P_0^{2j}$ to $P_0^{2j+2}$. There are $P_0^4$ lifts, all units. Thus the $B=4P_0^4$ children have equal reference masses, each $1/B$ of the parent mass. Their densities average to the parent density. If one is less than $\rho$, another exceeds the parent density by at least $\rho/B$, since the deficit exceeds $\rho$.

Let $J=\lceil KB/\rho\rceil+1$. A sequence of $J$ such increases would exceed the bound $K$ from \eqref{eq4}. Consequently some parent at a level $1\le j\le J$ has every child of density at least $\rho$. The choice of $J$ is independent of $\omega_1$. Once $\omega_1$ is specified, we use \eqref{eq4} for the finite family of all cells down through level $J+1$ with one common threshold on $Y$.

\sub{Residues and angles of the products}
Put $t=P_0^{2j}$ for the selected parent, and choose a Gaussian integer $r$ representing its residue, also a unit modulo $tP_0^2$. Write the parent angle interval as $[\gamma,\gamma+\omega)$ with $\omega=4^{1-j}\omega_1$. Use the following children, always restricting to primes of norm in $\A$.
\[
\begin{array}{ccl}
 \text{prime} & \text{angle interval} & \text{residue modulo }tP_0^2\\
 \hline
 \pi_1 & [\gamma+3\omega/4,\gamma+\omega) & r(1+it)\\
 \pi_2 & [\gamma+3\omega/4,\gamma+\omega) & r\\
 \pi_3,\ \pi_4 & [\gamma,\gamma+\omega/4) & r
\end{array}
\]
These are lifts of the parent residue. The last two choices can use the same prime. For any ordered choice define $m+in=\pi_1\pi_2\overline{\pi_3\pi_4}$. Then
\[
 m+in\equiv |r|^4(1+it)\pmod{tP_0^2},\qquad
 m\equiv n/t\equiv m-n\equiv m+n\equiv |r|^4\pmod{P_0^2}.
\]
In particular $t\mid n$, and the second congruence uses $P_0^2\mid t$. Each of the four forms is coprime to $P_0$ and is $1\bmod4$ because $|r|^2$ is odd and $4\mid P_0^2$. The sum of the first two angles minus the last two is in $[\omega,2\omega]$. We choose the starting width next so that this difference is the principal argument.

\topic{11}{Gaussian sieve}{Simultaneous sieving of the four forms}
\sub{A single choice of angles and window parameters}
Write $t_{\max}=P_0^{2J}$. Take the integer $B_1$ large enough that $\omega_1=2\pi/B_1$ satisfies
\[
 0<2\omega_1<\pi/4,\qquad
 2\lambda\log\bigl(1/\sin(4\omega_1)\bigr)>\log(2t_{\max})+1.
\]
Such a choice exists because $\lambda>0$ and $\sin(4\omega_1)$ tends to zero from above. Put $\omega_{\min}=4^{1-J}\omega_1$. Every product from the selected children has argument $\omega_{\min}\le\theta\le2\omega_1$. In particular $0<n<m$, and $d=n/t$ is a positive integer. Write
\[
 c=m^2+n^2,\qquad a=m^2-n^2,\qquad b'=2mn=2tmd .
\]
Since $a/c=\cos(2\theta)$ and $b'/c=\sin(2\theta)$, monotonicity on this range gives
\[
 2\lambda\log(c/b')>\log(2t)+1,\qquad
 \log(c/a)\ge\log\bigl(1/\cos(2\omega_{\min})\bigr)>0.
\]
Define
\[
 \begin{aligned}
 X_1&=m,\quad X_2=n/t,\quad X_3=m-n,\quad X_4=m+n,\\
 c_0&=\min\{\sin(\omega_{\min})/t_{\max},
               \ \cos(2\omega_1)-\sin(2\omega_1)\}>0 .
 \end{aligned}
\]
Each prime has absolute value in $[\sqrt{Y},\sqrt{eY})$, so $Y^2\le |m+in|<e^2Y^2$. The lower bounds for $X_2$ and $X_3$ follow by multiplying these radial and angular bounds. Also $X_4\ge X_1\ge X_3$, and $X_i\le2|m+in|$ for every $i$. Hence
\[
 c_0Y^2\le X_i\le 2e^2Y^2,\qquad
 \xi=\min\{1,c_0,\log(1/\cos(2\omega_{\min}))\}>0 .
\]
Use this $\xi$ to define $w,N$ as in Section 4. For $k_i=\lfloor(\log X_i)/2\rfloor$,
\[
 s+\tfrac12\log c_0-1\le k_i\le s+1+\tfrac12\log 2 .
\]
As $1-e^{-\xi}\le \xi\le c_0\le1$, the formula for $w$ gives $|k_i-s|\le w+1$. Thus for large $s$ each $k_i$ is positive and $X_i$ lies in
$[e^{2k_i},e^{2k_i+2})\cap\Z\subseteq[1,N]$. We have fixed $\rho,w_0,J$ before choosing $\omega_1$, and then $\xi$, all in terms of $\ep$ alone. The particular cells can depend on $\A$.

\sub{The bad residues form a subgroup}
Let $\mathcal Q=\{q\text{ prime}:w_0<q\le z\}$. For each $q\in\mathcal Q$, the four Gaussian primes are units modulo $q$ since their norms are primes at least $Y>z$. Also $q\nmid t$. Thus $q\mid\prod_i X_i$ is equivalent to $q\mid mn(m-n)(m+n)$. In $G_q$ this last condition describes the union of the nonzero scalar multiples of $1,i,1+i,1-i$. These four lines are distinct, and each nonzero element of each line is a unit since $q$ is odd. They form the subgroup $H_q$ generated by the scalars and $1+i$ because
\[
 (1+i)^2=2i,\qquad (1+i)^3=-2(1-i),\qquad (1+i)^4=-4.
\]
Its order is $4(q-1)$. By the unit count in Section 9 its index and indicator are
\[
 h_q=\frac{q-\chi_4(q)}4,\qquad
 B_q(x)=\ind_{H_q}(x)=u_q\sum_{\chi\in\widehat{G_q/H_q}}\chi(x),
 \qquad u_q=\frac1{h_q} .
\]
Here quotient characters are evaluated after projection to $G_q/H_q$. This is the orthogonality relation from Section 9. For $q>w_0\ge11$ we have $0<u_q\le1/3$.

Temporarily write $V$ for the local product below, distinct from the endpoint in \eqref{eq1}. With $U=\sum_{q\in\mathcal Q}u_q$, we have
\[
 U=4\log\log z+O_{w_0}(1),\qquad
 V=\prod_{q\in\mathcal Q}(1-u_q)\asymp_{w_0}(\log z)^{-4}.
\]
Indeed $u_q=4/q+O(q^{-2})$, so the estimates of Section 9 give the sum, and $\log V=-U+O(\sum_q u_q^2)=-U+O(1)$.

\sub{An inclusion--exclusion lower bound}
Choose a positive odd integer $\ell\sim(\log\log Y)^2$. For $x$ a unit at all primes in $\mathcal Q$ put
\[
 \mathcal L(x)=
 \sum_{\substack{D\subseteq\mathcal Q\\|D|\le\ell}}
       (-1)^{|D|}\prod_{q\in D}B_q(x).
\]
If $b>0$ of the indicators are one, Pascal's identity gives
$\mathcal L(x)=\sum_{j=0}^\ell(-1)^j\binom bj=-\binom{b-1}\ell\le0$,
where binomial coefficients above the upper index vanish. When $b=0$ the value is one. The primes at most $w_0$ have been excluded by the choice of residues. Consequently for our tuples
\[
  \mathcal L(m+in)\le\ind_{(X_1 X_2 X_3 X_4,W)=1}.
\]

\sub{Character coefficients with their minimal moduli}
Expand each $B_q$ using the quotient characters. Index a resulting character by the set $S\subseteq\mathcal Q$ of primes where its component is nonprincipal and by one nonprincipal quotient character at each $q\in S$. It is then a character modulo $d=\prod_{q\in S}q$, with all local factors nonprincipal. The Chinese remainder theorem makes this description unique on the product of the unit groups. All terms repeated through choices of principal factors combine to give the single coefficient
\[
 A_S=(-1)^{|S|}\prod_{q\in S}u_q
       \sum_{\substack{R'\subseteq\mathcal Q\setminus S\\ |R'|\le\ell-|S|}}
                 (-1)^{|R'|}\prod_{q\in R'}u_q.
\]
It vanishes if $|S|>\ell$. Otherwise $d$ is squarefree, coprime to $tP_0^2$, and
\[
 d\le D_{\rm ch}=z^\ell=Y^{o(1)}
\]
since $\ell s^{1/10}=o(s)$. These are among the indices of \eqref{eq4} for the children.

For $|S|\le\ell/2$, extending the inner sum to all $R'$ replaces $A_S$ by
\[
 (-1)^{|S|} V\prod_{q\in S}\frac{u_q}{1-u_q}.
\]
The absolute error is bounded uniformly by $\sum_{j>\ell/2}U^j/j!$, since every product of $j$ distinct factors appears $j!$ times in the expansion of $U^j$. For $m_0=\lfloor\ell/2\rfloor+1$ we have $m_0\ge2U$ for large $Y$. The tail is at most $2(eU/m_0)^{m_0}$ by the ratio of successive terms and $m_0!\ge(m_0/e)^{m_0}$, the latter following by integrating $\log u$. Since $U=O(\log\log Y)$, this is $o((\log Y)^{-A})$ for every fixed $A>0$. For $|S|>\ell/2$ we have directly
\[
 |A_S|\le 3^{-\ell/2}\prod_{q\in\mathcal Q}(1+u_q)
          \le 3^{-\ell/2} e^U ,
\]
with the same decay. For fixed $w_0$, both error bounds are eventually at most $V/w_0$. Moreover
\[
 \frac{u_q}{1-u_q}=\frac4{q-\chi_4(q)-4}\le\frac8q<\frac8{w_0}<1 .
\]
Thus for all sufficiently large $Y$,
\[
 A_\varnothing\ge 3V/4,\qquad
 \sup_{S\ne\varnothing}|A_S|\le 9V/w_0 .
\]
The constants in these two inequalities are independent of the cells and $w_0$.

\topic{12}{Gaussian sieve}{A positive reference count}
\sub{Averaging over the four prime choices}
Let $\C_i$ consist of the Gaussian primes in the $i$-th selected child whose norms lie in $\A$, and let $H_i$ be that child's reference mass. Then
\[
 |\C_i|\ge\rho H_i\gg_\ep Y/Q
\]
because the widths and moduli come from a fixed finite family. Choose $\pi_i$ independently and uniformly from these sets, allowing repetition. For each character $\chi$ in the expansion of $\mathcal L$ with its minimal modulus, put
\[
 B_i^*(\chi)=
 \begin{cases}
 |\C_i|^{-1}\displaystyle\sum_{\pi\in\C_i}\chi(\pi),& i=1,2,\\
 |\C_i|^{-1}\displaystyle\sum_{\pi\in\C_i}\chi(\bar\pi),& i=3,4 .
 \end{cases}
\]
Independence of the choices and multiplicativity give
$\E\chi(m+in)=\prod_i B_i^*(\chi)$. Each mean has modulus at most one. For each $i$,
\[
 \sum_{\chi\ne1}|B_i^*(\chi)|^2\le\frac{K^2 H_i^2}{|\C_i|^2}
                                    \le K^2/\rho^2 .
\]
Indeed the indices occur at most once in \eqref{eq4} by the minimal support convention. Conjugation is a ring automorphism modulo every rational modulus, so composition with conjugation also preserves distinctness and local nonprincipality. The estimates in \eqref{eq4} apply with the cutoff from Section 11.

Using the last two bounds and Cauchy--Schwarz for the first two factors, we obtain
\[
 \begin{aligned}
 \left|\E\mathcal L(m+in)-A_\varnothing\right|
 &\le\frac{9V}{w_0}\sum_{\chi\ne1}|B_1^*(\chi)B_2^*(\chi)|\\
 &\le\frac{9VK^2}{w_0\rho^2}\le V/4 .
 \end{aligned}
\]
The last inequality is exactly the requirement on $w_0$ in Section 10. The lower bound for the constant coefficient and the pointwise inclusion--exclusion inequality imply
\[
 \Pr\bigl((X_1X_2X_3X_4,W)=1\bigr)\ge V/2 .
\]
Only the prime choices were sampled independently. The four forms can be dependent.

\sub{Fixing the intervals while retaining the original tuple set}
Call an ordered tuple a survivor if all its forms are coprime to $W$. Each tuple has the same probability, so there are $\gg_\ep(Y/Q)^4(\log z)^{-4}$ survivors. Split these tuples according to the four indices $k_i=\lfloor(\log X_i)/2\rfloor$. There are at most $(2\lceil w+1\rceil+1)^4$ index vectors. Fix a vector for which the number of survivors is still $\gg_\ep(Y/Q)^4(\log z)^{-4}$.

Let $S_0$ be the set of \emph{all} ordered quadruples in $\C_1\times\C_2\times\C_3\times\C_4$ with these four indices, including the tuples that fail the coprimality condition. Thus the norms in every tuple belong to $\A$. Distinct tuples yielding the same $(m,n)$ are separate rows. For a row $a\in S_0$ denote its four values by $X_{ai}$, so that
\[
 X_{ai}\equiv1\bmod4,\qquad
 X_{ai}\in I_i=[e^{2k_i},e^{2k_i+2})\cap\Z\subseteq[1,N].
\]
The choices of $S_0$ and the indices use neither $\B$ nor the test functions below.

\sub{Size of the reference count}
For every sufficiently large integer $k$, partial summation gives
\[
 \begin{aligned}
 M_{\PP_k}
 &=\sum_{p\in\PP_k}\frac{\log p}{p}\\
 &=\frac{\vartheta_1(e^{k+1})}{e^{k+1}}-\frac{\vartheta_1(e^k)}{e^k}
    +\int_{e^k}^{e^{k+1}}\frac{\vartheta_1(u)}{u^2}\,du
    + O((k+1)e^{-k})\\
 &=\tfrac12+O(1/k).
 \end{aligned}
\]
The endpoint error allows either convention at $e^k,e^{k+1}$. The integral of the main term is $\tfrac12\int_{e^k}^{e^{k+1}}du/u=\tfrac12$, and the error estimate follows from Section 9. In particular all the chosen bins and their immediate neighbors are nonempty for large $s$, and for each chosen $k$,
\[
 M_{\PP_{k-1}}+M_{\PP_k}+M_{\PP_{k+1}}\le100M_{\PP_k}.
\]
For a survivor, all four weights $\siev(X_{ai})$ equal $W/\varphi(W)=\prod_{p\le z}(1-1/p)^{-1}\asymp\log z$ by Section 9. For every other row their product vanishes. The four factors of order $\log z$ cancel the factor $(\log z)^{-4}$ in the survivor bound. We obtain
\[
 Z=\left(\prod_{i=1}^4 M_{\PP_{k_i}}\right)
       \sum_{a\in S_0}\prod_{i=1}^4\siev(X_{ai})
                \gg_\ep Y^4/Q^4 .                                 \tag{5}\label{eq5}
\]

\sub{The comparison to be proved}
Let $F_i$ be real functions on the integers, zero outside $I_i$ and bounded in absolute value by $Q^{64}$. Suppose that for some $j$ the function $F_j$ is a discrepancy $D$ from Section 4 with bin $k_j$ satisfying \eqref{eq1} for $d=254$ and $A=10^{154}$. Sections 13--17 will prove
\[
 \left|\sum_{a\in S_0}\prod_{i=1}^4 F_i(X_{ai})\right|\le Z/128 .   \tag{6}\label{eq6}
\]

\topic{13}{Finite transfer}{The arithmetic of collisions}
To prove \eqref{eq6} we will compare averages along short progressions with the uniform cube averages of Section 4. We first count the coincidences that arise when two progressions are sampled independently. The comparison uses the idea of quantitative concatenation from Kravitz, Kuca and Leng [\paperref{10}]. See Green and Sawhney [\paperref{7}, Section 5 and Appendix B] and the treatment of several forms by Achenjang and Woo [\paperref{9}, Sections 7--8]. We give the finite estimates in full.

\sub{Difference laws and their normalization}
Put $G=\Z/L\Z$. Averages over $G$ give each element mass $1/L$. For a probability law $\mu$ on $G$, write $\partial\mu$ for the law of $A=X'-X$ with $X,X'$ independent of law $\mu$. Given a second law $\nu$, independently draw $B$ with law $\partial\nu$. Put
\[
 W_{\mu,\nu}(h)=L\Pr(B-A=h),\qquad
 \mathcal C(\mu,\nu)=\E_{h\in G} W_{\mu,\nu}(h)^2 .
\]
Thus $\E_h W_{\mu,\nu}(h)=1$. For every function $F$ on $G$ we have
$\E F(B-A)=\E_{h\in G} W_{\mu,\nu}(h)F(h)$. In particular
\[
  \mathcal C(\mu,\nu)=L\sum_{h\in G}\Pr(B-A=h)^2
                 \le \max_h W_{\mu,\nu}(h).
\]

\sub{A fibre of two progressions}
For an integer $H\ge1$, write $[H]_0=\{0,\ldots,H-1\}$. Let $\mu_a$ be the law on $G$ of $ax$ for $x$ uniform on $[H]_0$. If $a,b$ are positive integers and $(a+b)H\le L$, then
\[
 \mathcal C(\mu_a,\mu_b)
 \le \frac{L}{H^2}\left(1+H\frac{\gcd(a,b)}{\max(a,b)}\right).
\]
Indeed, for four independent uniform draws $x,x',y,y'$ from $[H]_0$ we have
\[
    B-A=b(y'-y)-a(x'-x)=(ax+by')-(ax'+by).
\]
Conditional on $x',y$, the probability of any value of this difference is at most the largest fibre size of $(x,y')\mapsto ax+by'\bmod L$, divided by $H^2$. All the sums lie in $[0,(a+b)(H-1)]$, so two congruent sums are equal as integers.

Suppose $a\ge b$ and let $g=\gcd(a,b)$. In one fibre the second coordinates differ by multiples of $a/g$, since $a$ divides $b$ times their difference. Each second coordinate determines the first. There are at most
$1+\lfloor (H-1)g/a\rfloor$ points, by the length of the interval of second coordinates. Interchange the two coordinates if $b>a$. Multiplying the probability bound by $L$ gives the claim.

\sub{Averaging over the integer steps}
Write $D$ locally for a positive integer bound on the steps. We have
\[
\begin{aligned}
 \sum_{a,b=1}^D\frac{\gcd(a,b)}{\max(a,b)}
 &\le 2\sum_{a=1}^D\frac1a\sum_{b=1}^a\sum_{\substack{d\mid a\\d\mid b}}d
  =2\sum_{a=1}^D\sum_{d\mid a}1 \\
 &=2\sum_{d=1}^D\lfloor D/d\rfloor
 \le 2D(1+\log D).
\end{aligned}
\]
The common divisors include the gcd, and each $d\mid a$ divides exactly $a/d$ of the integers $1,\ldots,a$.

Let $i,j$ be independent samples from the same finite probability space. Suppose $a(i)\in\{1,\ldots,D\}$ and $\Pr(a(i)=v)\le M$ for every $v$. When $2DH\le L$, the bound for two progressions and independence give
\[
 \E_{i,j}\mathcal C(\mu_{a(i)},\mu_{a(j)})
 \le \frac L{H^2}\bigl(1+2HM^2D(1+\log D)\bigr).
\]
Here only the gcd term requires the upper bound $M^2$ on each pair of masses. The constant term has total mass one. In particular, if
\[
 Q\ge2,\qquad M\le Q^{531}/H,\qquad L/H^2\le Q^4,
 \qquad 2D(1+\log D)\le HQ^4 ,
\]
then $2HM^2D(1+\log D)\le Q^{1066}$ and the mean collision cost is at most $Q^4(1+Q^{1066})\le Q^{1100}$.

\sub{A planar counting lemma}
The steps in Sections 16--17 come from determinants. We record the related count for lattice points. For $c=(r,s)\in\Z^2\setminus\{0\}$ put $g=\gcd(|r|,|s|)$ and $\|c\|=(r^2+s^2)^{1/2}$. In a closed disk of radius $\rho$, any level $c\cdot v=n$ contains at most
\[
                     1+\frac{2\rho g}{\|c\|}
\]
integer points. Indeed, if one solution is $v_0$, all solutions have the form $v_0+m(-s/g,r/g)$ with $m\in\Z$. For $rs\ne0$ this follows by dividing the homogeneous equation by $g$ and using coprimality, and for $rs=0$ it follows by fixing one coordinate. Consecutive solutions have spacing $\|c\|/g$, and a chord has length at most $2\rho$. The entire disk contains at most $(1+2\rho)^2$ lattice points, by projection to the two coordinate axes. Both bounds also apply to any subset of the lattice in the disk.

\topic{14}{Finite transfer}{From seven directions to order 254}
We prove an estimate for directions which can share a common random index. The test functions $f,F,g$ are real and bounded in absolute value by one. All distributions are finite.

\sub{Cube products}
For a list $t=(t_1,\ldots,t_m)$ of increments in $G$, write $t_E=\sum_{\ell\in E}t_\ell$ for $E\subseteq\{1,\ldots,m\}$. Set
\[
 I_t f(x)=\prod_{E\subseteq\{1,\ldots,m\}} f(x+t_E),
 \qquad
 P_t f(x)=\prod_{\varnothing\ne E\subseteq\{1,\ldots,m\}} f(x+t_E).
\]
Each subset supplies its own factor even if vertices coincide. Thus $I_t f=fP_t f$ also at zeros, and $I_\varnothing f=f$, $P_\varnothing f=1$. We write $(a,t)$ for a list with first entry $a$ and remaining list $t$. Splitting the subsets according to whether they contain this first position gives
\[
 P_{(a,t)}f(x)=P_t f(x) I_t f(x+a)
             = f(x+a)P_t(\Delta_a f)(x).
\]
Here $\Delta_a f(x)=f(x)f(x+a)$ as in Section 4. Both $I_t$ and $P_t$ preserve products and commute with translations. We have $I_u I_t=I_{(u,t)}=I_t I_u$ as operators, and $I_u P_t f=P_t I_u f$ by expanding the product over all subsets of the $u$ positions and all nonempty subsets of the $t$ positions.

For independent uniform increments $w\in G^d$, $C_d(f)=\E_{w,x} I_w f(x)$. In particular $C_0(f)=\E_x f(x)$ may be signed. For $d\ge0$,
\[
 C_{d+1}(f)=\E_{w\in G^d}\bigl(\E_x I_w f(x)\bigr)^2\ge0,
\]
since $x$ and $x+h$ are independent uniform points when $x,h$ are independent and uniform on $G$.

\sub{The joint sampling rule}
Sample an index $i$ once. Given $i$, draw $k$ increments $a_\ell$ independently, with laws $\partial\mu_\ell(i)$ for $\ell=1,\ldots,k$. The laws $\mu_\ell(i)$ are arbitrary probability measures on $G$. Write
\[
 J_{k,d}(f)=\E_{i,a_1,\ldots,a_k} C_d(I_{(a_1,\ldots,a_k)}f).
\]
We suppress the list of laws in the notation. The uniform variables in $C_d$ are independent of the index and increments. For independent copies $i,j$ of the index assume
\[
   \E_{i,j}\mathcal C(\mu_\ell(i),\mu_\ell(j))\le R
        \quad(1\le\ell\le k),\qquad R\ge1 .
\]
We need only the separate bound for each position. The steps in different positions may depend on $i$ in any way.

\sub{Removing a product with its origin omitted}
For $a$ of law $\partial\mu$, independent of uniform $x$, let $M_\mu F(z)=\E_{X\sim\mu}F(z+X)$. Using $x=z+X$, $a=X'-X$ for independent $X,X'$ and uniform $z$, we obtain
\[
\begin{aligned}
 \bigl(\E_{x,a} F(x)g(x+a)\bigr)^2
 &=\bigl(\E_z M_\mu F(z) M_\mu g(z)\bigr)^2\\
 &\le \E_z(M_\mu F(z))^2\,\E_z(M_\mu g(z))^2\\
 &\le \E_z(M_\mu F(z))^2
   =\E_{x,a}\Delta_a F(x).
\end{aligned}
\]
The last identity uses two independent draws from $\mu$. Now let $t$ have $m$ independent increments, each from the difference law of its own fixed measure. We claim that
\[
       \bigl(\E_{x,t} F(x)P_t g(x)\bigr)^{2^m}
                 \le \E_{x,t} I_t F(x).
\]
For $m=0$ this is equality. Otherwise put $t=(a,s)$. Jensen's inequality for the square, followed at fixed $s$ by the preceding estimate with functions $F P_s g$ and $I_s g$, gives
\[
\begin{aligned}
 \bigl(\E_{x,t} F(x)P_tg(x)\bigr)^2
 &\le \E_s\bigl(\E_{x,a} F(x)P_sg(x) I_sg(x+a)\bigr)^2 \\
 &\le \E_{a,s,x}\Delta_a F(x)P_s(\Delta_a g)(x).
\end{aligned}
\]
Raise the nonnegative bound to $b=2^{m-1}$. The function $z\mapsto z^b$ on $\R$ is linear or convex with even exponent. Moving this power inside the $a$ average by Jensen, then applying the induction hypothesis at fixed $a$, gives
\[
 \E_a\bigl(\E_{s,x}\Delta_a F(x)P_s(\Delta_a g)(x)\bigr)^b
 \le \E_{a,s,x} I_s(\Delta_a F)(x)=\E_{t,x} I_t F(x).
\]
The law of $s$ is unchanged on fixing $a$ by independence. This proves the claim.

\sub{Duplicating the list of directions}
First take $d=0$ and $k\ge1$. Write $m=k-1$, $q=2^m$, and let $(i,a,t)$ and $(j,b,u)$ be independent copies of the sample, where $a,b$ are the first increments and $t,u$ are the respective tails of length $m$. Conditional on $i,j$ all these increments are independent. With $J=J_{k,0}(f)$, Cauchy--Schwarz in $x$ and $|f|\le1$ give
\[
\begin{aligned}
 J^2
 &=\bigl(\E_x f(x)\E_{i,a,t}P_{(a,t)}f(x)\bigr)^2\\
 &\le \E_x\bigl(\E_{i,a,t}P_{(a,t)}f(x)\bigr)^2\\
 &=\E_{i,j,a,b,u}\E_{t,x}
 f(x+a)f(x+b) P_u(\Delta_b f)(x) P_t(\Delta_a f)(x).
\end{aligned}
\]
In this and subsequent displays, the increments are sampled conditionally on their respective indices. At fixed $i,j,a,b,u$, set
\[
             F(x)=f(x+a)f(x+b)P_u(\Delta_b f)(x).
\]
Raise the bound to $q$ and use Jensen over $i,j,a,b,u$. The preceding claim for the $t$ list gives
\[
\begin{aligned}
 J^{2q}
 &\le \E_{i,j,a,b,u}\bigl(\E_{t,x} F(x)P_t(\Delta_a f)(x)\bigr)^q \\
 &\le \E_{i,j,a,b,u,t,x} I_t F(x)\\
 &=\E_{i,j,a,b,t}\E_{u,x}
     (I_t f)(x+a)(I_t f)(x+b) P_u(I_t\Delta_b f)(x).
\end{aligned}
\]
The two factors outside $P_u$ in the last line are independent of $u$ at fixed $i,j,a,b,t,x$. Raising the bound to $q$ again and applying Jensen over $i,j,a,b,t$ permits the same claim for the $u$ list, now with functions
\[
 F_1(x)=(I_t f)(x+a)(I_t f)(x+b),\qquad g_1=I_t\Delta_b f .
\]
It follows that, with $g=I_u I_t f$,
\[
\begin{aligned}
 J^{2q^2}
 &\le\E_{i,j,a,b,t}\bigl(\E_{u,x} F_1(x)P_u g_1(x)\bigr)^q\\
 &\le\E_{i,j,a,b,t,u,x} g(x+a)g(x+b)
  =\E_{i,j,a,b,t,u}\E_x\Delta_{b-a}g(x).
\end{aligned}
\]
The last equality translates uniform $x$ at fixed increments. When $k=1$ the two tail steps have exponent one, so all these inequalities cover empty tails.

\sub{Replacing the remaining nonuniform difference}
Given $i,j,t,u$, the law of $b-a$ has density $W_{ij}=W_{\mu_1(i),\mu_1(j)}$ with respect to uniform measure on $G$. This is where conditional independence of the first increments from their tails is used. Put $A_g(h)=\E_x\Delta_h g(x)$. Since $J^{2q^2}\ge0$, we may square the preceding bound. With $h$ independent and uniform, Cauchy--Schwarz on the \emph{joint} space of $i,j,t,u,h$ gives
\[
\begin{aligned}
 J^{4q^2}
 &\le \bigl(\E_{i,j,t,u,h} W_{ij}(h) A_g(h)\bigr)^2\\
 &\le \bigl(\E_{i,j,h}W_{ij}(h)^2\bigr)
       \bigl(\E_{i,j,t,u}\E_h A_g(h)^2\bigr)\\
 &\le R\,\E_{i,j,t,u} C_2(I_u I_t f).
\end{aligned}
\]
Indeed $C_2(g)=\E_h(\E_x\Delta_h g(x))^2$. No independence between $W_{ij}$ and $g$ was assumed. Since $4q^2=2^{2k}$, this completes one reduction for $d=0$.

For $d\ge0$ use $J_{k,d}(f)=\E_{w\in G^d}J_{k,0}(I_w f)$. Jensen with exponent $2^{2k}$ and the reduction at fixed $w$ show that
\[
       J_{k,d}(f)^{2^{2k}}
         \le R\,\E_{i,j,t,u} C_{d+2}(I_u I_t f).
\]
Here $I_w$ commutes with the tail products and $\E_w C_2(I_w g)=C_{d+2}(g)$.

\sub{Iteration and the power loss}
Let $n_0=e_0=0$, $n_k=2+2n_{k-1}$, $e_k=2k+2e_{k-1}$ and $p_k=2^{e_k}$. We prove for all $d\ge0$ that
\[
               J_{k,d}(f)^{p_k}\le R^{p_k-1} C_{d+n_k}(f).
\]
The base case is the identity $J_{0,d}(f)=C_d(f)$, including signed $C_0$. For the induction step let $r=p_{k-1}$, $n=n_{k-1}$ and
\[
        B=\E_{i,j,t,u} C_{d+2}(I_u I_t f)
         =\E_{i,t} J_{k-1,d+2}(I_t f),
\]
where the inner $J$ uses the independent index $j$ and the tail laws in positions $2,\ldots,k$. Those laws retain the collision bound. By Jensen and induction at fixed $i,t$,
\[
 B^r\le \E_{i,t}J_{k-1,d+2}(I_t f)^r
     \le R^{r-1}\E_{i,t}C_{d+2+n}(I_t f)
     =R^{r-1}J_{k-1,d+2+n}(f).
\]
Both sides are nonnegative by the positivity of uniform cubes of positive order. Apply induction once more, now to the list with index $i$, to obtain
\[
 B^{r^2}\le R^{r(r-1)+(r-1)} C_{d+2+2n}(f).
\]
Raising the one-step reduction to $r^2$ gives exponent $2^{2k}r^2=p_k$ on $J_{k,d}$ and exponent $r^2+r(r-1)+(r-1)=2r^2-1\le p_k-1$ on $R$. Since $R\ge1$, this proves the assertion.

The recurrences give $n_k=2^{k+1}-2$ and $e_k=2^{k+2}-2k-4$ by substitution. Hence $n_7=254$ and $p_7=2^{494}$. For $Q\ge2$, $R=Q^{1100}$ and $C_{254}(f)\le Q^{-10^{154}}$ we conclude
\[
       |J_{7,0}(f)|\le Q^{1100-10^{154}/2^{494}}<Q^{-70000}.
\]
Indeed $2^{494}=10^{150}(1.024)^{50}/64<10^{149}$, using $(1.024)^{50}\le e^{6/5}<6$. Thus $71100\cdot 2^{494}<10^{154}$.

\topic{15}{Finite transfer}{Lattice sums with boundaries}
Let $\Gamma$ be an additive abelian group, $S,T\subseteq\Gamma$ finite, and $o:\Gamma\to G$ an additive map. Let $C>0$ satisfy
\[
        |T|\le C,\qquad
        \#\{v\in T:o(v)=x\}\le C/L \quad (x\in G).
\]
Let $f:G\to[-1,1]$ and $g_1,\ldots,g_7:\Gamma\to[-1,1]$ be real functions. We reserve $g_7=r$ for the last step. Each row $\ell$ has a positive integer step $a_\ell$ and translations $u_{\ell,h}\in\Gamma$ for $h\in[H]_0$. We assume, for all $v\in\Gamma$ and all $\ell,h$,
\[
       g_\ell(v+u_{\ell,h})=g_\ell(v),\qquad
       o(u_{\ell,h})=a_\ell h\bmod L.
\]
For every $u=u_{\ell,h}$, including the translations of row seven, assume
\[
 S-u\subseteq T,\qquad
 v\in T,\ v+u\notin S\ \Longrightarrow\ f(o(v+u))r(v+u)=0 .
\]
Here $S-u=\{v:v+u\in S\}$. We bound
\[
              J=\frac1C\sum_{v\in S}f(o(v))\prod_{\ell=1}^7 g_\ell(v).
\]

\sub{The products after several rows have been removed}
Independently choose $h_\ell,h'_\ell$ uniform in $[H]_0$ for each $\ell$. Put
\[
   d_\ell=u_{\ell,h'_\ell}-u_{\ell,h_\ell},\qquad
   \eta_\ell=o(d_\ell)=a_\ell(h'_\ell-h_\ell)\bmod L .
\]
For $0\le m\le6$ fix the first $m$ pairs and set
\[
\begin{aligned}
 f_m&=I_{(\eta_1,\ldots,\eta_m)}f,\qquad
 g_{\ell,m}=I_{(d_1,\ldots,d_m)}g_\ell\quad(\ell>m),\\
 V_m&=\frac1C\sum_{v\in S} f_m(o(v))\prod_{\ell=m+1}^7 g_{\ell,m}(v).
\end{aligned}
\]
We use the same subset product on $\Gamma$. Thus $V_0=J$. Each remaining row retains its invariance factor by factor, and all functions remain bounded in absolute value by one. The two empty subsets give the factor $f(o(w))r(w)$ in $f_m(o(w))g_{7,m}(w)$, preserving all boundary zeros.

\sub{A translation identity and the first six squares}
Put $\ell=m+1$, $g=g_{\ell,m}$ and $u_h=u_{\ell,h}$. Factor the summand as $g(v)K(v)$ with
\[
         K(v)=f_m(o(v))\prod_{b=\ell+1}^7g_{b,m}(v).
\]
For each $h$ the substitution $w=v+u_h$ gives
\[
     CV_m=\sum_{v\in T}g(v+u_h)K(v+u_h)
          =\sum_{v\in T}g(v)K(v+u_h).
\]
Indeed, $T+u_h$ contains $S$, the full product vanishes on $(T+u_h)\setminus S$, and $g$ is invariant. Average in $h$ and use Cauchy--Schwarz on $T$ with $\sum_{v\in T}g(v)^2\le |T|\le C$ to get
\[
 \begin{aligned}
 V_m^2
 &\le \frac1{C^2}\Big(\sum_{v\in T}g(v)^2\Big)
                  \sum_{v\in T}\bigl(\E_h K(v+u_h)\bigr)^2\\
 &\le \frac1C\sum_{v\in T}\bigl(\E_h K(v+u_h)\bigr)^2.
 \end{aligned}
\]
If $0\le m<6$, $K$ still contains the target and the reserved row. Hence $K(v+u_h)=0$ for $v\in T$ with $v+u_h\notin S$. Expand the square with independent $h,h'$ and put $w=v+u_h$ to obtain
\[
 \begin{aligned}
 \frac1C\sum_{v\in T}\bigl(\E_h K(v+u_h)\bigr)^2
 &=\E_{h,h'}\frac1C\sum_{w\in S} K(w)K(w+u_{h'}-u_h)\\
 &=\E_{h_\ell,h'_\ell}V_{m+1}.
 \end{aligned}
\]
By additivity of $o$ the new increments are $d_\ell$ for each remaining row and $\eta_\ell$ for the target. Only the first factor restricts the sum to $S$. The second argument of $K$ may be anywhere in $\Gamma$, so the boundary assumptions need only single translations.

Let $\E_{\le m}$ average the first $m$ pairs. Induction gives $|J|^{2^m}\le\E_{\le m} V_m$ for $1\le m\le6$. The first step is $J^2\le\E_{\le1}V_1$. For the next steps Jensen gives
\[
 |J|^{2^{m+1}}\le(\E_{\le m}V_m)^2
       \le \E_{\le m} V_m^2\le\E_{\le m+1}V_{m+1}\qquad(1\le m<6).
\]

\sub{The reserved row and the fibre bound}
For $m=6$ the translation identity still holds because the full product includes $g_{7,6}$. Now $K=f_6\circ o$ alone may be nonzero outside $S$. Keep the nonnegative square over $T$ and group its terms by $x=o(v)$. Writing $m_T(x)=\#\{v\in T:o(v)=x\}$, we obtain
\[
\begin{aligned}
 V_6^2
 &\le \frac1C\sum_{x\in G} m_T(x)
                \bigl(\E_h f_6(x+a_7 h)\bigr)^2\\
 &\le \frac1L\sum_{x\in G}\bigl(\E_h f_6(x+a_7 h)\bigr)^2\\
 &=\E_{x,h,h'}f_6(x+a_7 h)f_6(x+a_7 h')
  =\E_{x,h_7,h'_7}\Delta_{\eta_7}f_6(x).
\end{aligned}
\]
The last equality translates uniform $x$ at fixed $h,h'$. Thus the seventh square and Jensen give
\[
     |J|^{128}\le(\E_{\le6}V_6)^2
          \le\E_{\le6}V_6^2
          \le \E_{\le7}\E_{x\in G} I_{(\eta_1,\ldots,\eta_7)} f(x).
\]
Each $\eta_\ell$ has the difference law $\partial\mu_{a_\ell}$ from Section 13.

\sub{Averaging the local correlations}
A finite random index $i$ may specify $\Gamma_i,S_i,T_i,o_i$, the rows, translations and steps $a_\ell(i)$. Keep $C,H,L,f$ common, and sample the pairs independently given $i$. Write $J_i$ for the resulting correlation, allowing $S_i=T_i=\varnothing$ with $J_i=0$. Averaging gives $\E_i|J_i|^{128}\le J_{7,0}(f)$ with $\mu_\ell(i)=\mu_{a_\ell(i)}$. If each position has mean collision cost at most $Q^{1100}$ and $C_{254}(f)\le Q^{-10^{154}}$, Section 14 and $70000>128\cdot540$ give
\[
       \E_i |J_i|^{128}<Q^{-70000},\qquad
       \E_i |J_i|\le\bigl(\E_i |J_i|^{128}\bigr)^{1/128}
                    < Q^{-540}.
\]

\topic{16}{Lattice construction}{Expanding the Gaussian samples}
Fix inputs $F_1,\ldots,F_4$ and any pivot $j$ as in \eqref{eq6}. Extend each input by zero on all rational arguments outside its prescribed set of positive integers. Use the four sets of Gaussian primes $\C_\ell$ from Section 12 and put $U=\C_1$. For some $c_\ep>0$, Section 12 and the disk bound of Section 13 give
\[
             c_\ep Y/Q\le |\C_\ell|\ll Y ,
\]
since all these primes have modulus in $[\sqrt Y,\sqrt{eY})$. By Section 10 we have $1\le t\le t_{\max}:=P_0^{2J}=O_\ep(1)$.

\sub{Separating the first prime}
Identify $v\in\Z[\mathrm i]$ with its column of real and imaginary parts. Write
\[
 \nu(v)=\#\{(\pi_2,\pi_3,\pi_4)\in \C_2\times \C_3\times \C_4:
                        \pi_2\overline{\pi_3\pi_4}=v\}.
\]
As in Section 10, elements of rational prime norm are Gaussian primes and $\Z[\mathrm i]$ has unique factorization. It follows that $\nu(v)\le 3!\,4^3$. Indeed, one can permute the three prime factors and choose one of four associates for each, after which undoing the conjugations determines the tuple. This upper bound allows coincident factors.

For $u=x+\mathrm i y\in U$, the four numerators of the forms on $uv$ have rows
\[
 a_1(u)=(x,-y),\quad a_2(u)=(y,x),\quad
 a_3(u)=a_1(u)-a_2(u),\quad a_4(u)=a_1(u)+a_2(u).
\]
With $(r_1,r_2,r_3,r_4)=(1,t,1,1)$ put
\[
 K_u(v)=\prod_{\ell=1}^4\bigl(Q^{-64}F_\ell(a_\ell(u)v/r_\ell)\bigr),
 \qquad \beta_v=|U|Q^{256}\nu(v).
\]
Then $|K_u|\le1$. Let $S$ be the closed disk of lattice points about zero of radius $C_0Y^{3/2}$, with $C_0\ge e^{3/2}$ to be fixed in Section 17. It contains the support of $\nu$, since $|\pi_2\overline{\pi_3\pi_4}|<(eY)^{3/2}$. The bins defining $S_0$ are enforced by the inputs, and $\nu$ retains the ordered multiplicities before binning. Thus
\[
 \mathcal T:=\sum_{a\in S_0}\prod_{\ell=1}^4 F_\ell(X_{a\ell})
             =\sum_{v\in S}\beta_v\,\E_{u\in U} K_u(v).                 \tag{7}\label{eq7}
\]
Here $\sum_v\nu(v)^2\le 3!\,4^3 |\C_2||\C_3||\C_4|\ll Y^3$, so
$\sum_v\beta_v^2\ll Y^5Q^{512}$.

\sub{The square and its normalization}
Take $i=(u,u')$ uniformly on $U^2$, including the diagonal. For a common $C=C_1Y^3\ge |S|$ to be chosen in Section 17, put
\[
 B_i=\frac1C\sum_{v\in S} K_u(v)K_{u'}(v).
\]
We have $|B_i|\le1$. Independence of the two draws and Cauchy--Schwarz in \eqref{eq7} give
\[
  \E_i B_i=\frac1C\sum_{v\in S}\bigl(\E_u K_u(v)\bigr)^2\ge0,
  \qquad
  |\mathcal T|^2\le \Bigl(C\sum_v\beta_v^2\Bigr)\E_i B_i .
\]

\sub{The pivot and the other seven rows}
Take the unprimed pivot $a_0=a_j(u)$ with divisor $r_0=r_j$. Denote the seven other rows from the two copies by $b_1,\ldots,b_7$, in an order fixed by $j$, with $b_7$ a different unprimed row. Write $k(\ell)\in\{1,2,3,4\}$ for the input index of $b_\ell$ and $\widetilde r_\ell=r_{k(\ell)}$ for its divisor. Even when two sampled rows agree we keep their positions distinct.

All eight row lengths lie in $[\sqrt Y,\sqrt{2eY}]$, and all rows are primitive. In fact $x^2+y^2$ is an odd prime, so $x,y$ are coprime and of opposite parity. Consequently $x+y$ and $x-y$ are both odd, and their gcd divides both $2x$ and $2y$, hence equals one. This proves primitivity for the two combined rows as well. The argument applies also to $u'$.

Set $\delta_\ell(i)=|\det(a_0,b_\ell)|$ and $D_*=\lceil 2eY\rceil$. By the length bounds $\delta_\ell(i)\le D_*$. The unprimed rows are obtained from $a_1(u),a_2(u)$ using coefficient pairs
\[
                (1,0),\quad (0,1),\quad (1,-1),\quad (1,1).
\]
Two distinct pairs have determinant of magnitude one, except for the last two where it is two. As $\det(a_1(u),a_2(u))=|u|^2$, each unprimed $b_\ell$ gives $\delta_\ell(i)=|u|^2$ or $2|u|^2$ with a fixed multiplier. Each norm has at most eight representatives, since $p=u\bar u$ and unique factorization force any other representative of $p$ to be an associate of $u$ or $\bar u$. Thus these three determinants are at least $Y$ and every value has probability at most $8/|U|$.

\sub{The four primed rows}
For a primed row, condition on $u$ and write $b_\ell^{\top}=B(x',y')^{\top}$ for $u'=x'+\mathrm i y'$. According to the input index, $B$ is one of
\[
 B_1=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 B_2=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 B_3=B_1-B_2,\quad B_4=B_1+B_2 .
\]
Thus $BB^{\top}=\kappa I_2$ and $|\det B|=\kappa$ for $\kappa=1$ or $2$. The signed determinant is the linear form in $(x',y')$ with coefficient row
\[
                         c=(-a_{0,2},a_{0,1})B .
\]
We have $\|c\|=\sqrt\kappa\,\|a_0\|\ge\sqrt Y$. Since
\[
                 c\,\operatorname{adj}(B)=\det(B)(-a_{0,2},a_{0,1}),
\]
the gcd of the entries of $c$ divides $\kappa$ by primitivity of $a_0$. On each level of this form the lattice spacing is at least $\sqrt Y/2$. The two possible signed levels of a fixed absolute determinant together contain at most $2(1+4\sqrt e)<16$ lattice points in the disk of radius $\sqrt{eY}$ by Section 13. This also bounds the count at zero. Hence each value has conditional probability at most $16/|U|$.

\sub{Removing zero determinants}
Call $i$ exceptional if any determinant is zero. Only the four primed rows can cause this, so
\[
 \Pr(i\text{ exceptional})\le 64/|U|\le 64Q/(c_\ep Y)\le Q^{-540}
\]
for sufficiently large $s$, since $Y=e^s$ and $Q=s+2$. Define $A_\ell(i)=\delta_\ell(i)$ for ordinary pairs and $A_\ell(i)=1$ for exceptional pairs, for all seven positions. Each $A_\ell$ takes values in $[1,D_*]\cap\Z$ and
\[
                   \sup_a\Pr(A_\ell(i)=a)\le 80/|U|\ll_\ep Q/Y .
\]

\topic{17}{Lattice construction}{Domains, fibres and the comparison}
In this section take $H=\lfloor Y\rfloor$. For each $i$ use the seven laws $\mu_{A_\ell(i)}$ of $A_\ell(i)h\bmod L$ for uniform $h\in[H]_0$ as in Section 13. All draws for their differences are independent conditional on $i$. The seven integers $A_\ell(i)$ may depend on one another.

Since $N=\lceil e^{2w+4}Y^2\rceil$, $w>2$ and $L=2N+1$, we have
\[
 D_*H\le(2e+1)Y^2<N,\qquad 2D_*H<L .
\]
Moreover $L/H^2\ll_\ep1$ and $2D_*(1+\log D_*)\ll HQ$. For large $s$ these are bounded by $Q^4$ and $HQ^4$, respectively, and the atom bound of Section 16 is at most $M=Q^{531}/H$. Thus Section 13 with $D=D_*$ gives mean collision cost at most $R=Q^{1100}$ for each of the seven laws.

\sub{Representing an ordinary pair}
Let $f$ be $Q^{-64}F_j$ on the residues $[1,N]$ of $G=\Z/L\Z$ and zero elsewhere. This function is common to every pair. For an ordinary pair use the additive group
\[
 \Gamma_i=\{v\in\Z^2:r_0\mid a_0v\},\qquad
 \lambda_i(v)=a_0v/r_0\in\Z,\qquad o_i(v)=\lambda_i(v)\bmod L .
\]
Both maps are additive. Define the seven functions on all of $\Gamma_i$ by
\[
 g_{\ell,i}(v)=Q^{-64}F_{k(\ell)}(b_\ell v/\widetilde r_\ell).
\]
They have absolute value at most one and vanish on nonintegral arguments of $F_{k(\ell)}$. Reserve $g_{7,i}$ for the last step of Section 15. Take
\[
 S_i=\{v\in\Gamma_i:0\le\lambda_i(v)\le N,\quad 0\le b_7v\le \widetilde r_7N\}.
\]
The matrix with rows $a_0,b_7$ has determinant of magnitude at least $Y$. Its adjugate has Frobenius norm at most $2\sqrt{eY}$ by the row bounds. Hence its inverse has operator norm at most $2\sqrt e/\sqrt Y$, so
\[
            \|v\|\le 2\sqrt{2e}\,t_{\max}N/\sqrt Y\qquad (v\in S_i).
\]
Choosing $C_0=\max\{e^{3/2},2\sqrt{2e}\,t_{\max}(e^{2w+4}+1)\}$ ensures $S_i\subseteq S$ for every ordinary pair. On $\Z^2\setminus S_i$ the product $K_uK_{u'}$ vanishes by the pivot or the reserved factor, including when the pivot argument is nonintegral. On $S_i$ the pivot lift is in $[0,N]$, where the cyclic representative gives exactly its value. Consequently
\[
             B_i=J_i:=\frac1C\sum_{v\in S_i}f(o_i(v))\prod_{\ell=1}^7g_{\ell,i}(v).
\]

\sub{Translations and fibres}
For $1\le \ell\le7$ and $0\le h<H$ use
\[
 \tau_{\ell,h}=\operatorname{sgn}(\det(a_0,b_\ell))\,r_0h
                    (b_{\ell,2},-b_{\ell,1})^{\top}.
\]
Then $a_0\tau_{\ell,h}=r_0A_\ell(i)h$, so $\tau_{\ell,h}\in\Gamma_i$ and $\lambda_i(\tau_{\ell,h})=A_\ell(i)h$. Also $b_\ell\tau_{\ell,h}=0$, preserving $g_{\ell,i}$ everywhere. Let
\[
 T_i=\bigcup_{\ell=1}^7\ \bigcup_{0\le h<H}\{v-\tau_{\ell,h}:v\in S_i\}.
\]
Every shift has length at most $t_{\max}H\sqrt{2eY}$. Thus $T_i$ is in the disk of radius $C_2Y^{3/2}$ for $C_2=C_0+t_{\max}\sqrt{2e}$, giving $|T_i|\ll_\ep Y^3$.

The lifts $\lambda_i(v)$ on $T_i$ lie in $[-D_*H,N]$, an interval of length less than $L$. Thus each residue fibre of $o_i$ on $T_i$ lies on a single line $a_0v=r_0m$ for some integer $m$, if it is nonempty. By primitivity of $a_0$ its lattice spacing is $\|a_0\|\ge\sqrt Y$, so Section 13 bounds its size by $1+2C_2Y$. We have $L\le(2e^{2w+4}+3)Y^2$ and both $|S|$ and $|T_i|$ are at most $(1+2C_2)^2Y^3$. We may therefore take
\[
   C_1=(1+2C_2)^2+(2e^{2w+4}+3)(1+2C_2)=O_\ep(1).
\]
Then $C=C_1Y^3$ dominates $|S|$, every $|T_i|$, and $L$ times every such fibre size.

\sub{Boundary zeros}
For $v\in T_i$ and every choice of $\ell,h$, $w'=v+\tau_{\ell,h}$ satisfies
\[
             -D_*H\le\lambda_i(w')\le N+D_*H .
\]
This interval is contained in $(-N,2N)$. With $L=2N+1$ the only integers there reducing into $[1,N]$ are $1,\ldots,N$ themselves. If $w'\notin S_i$, either the lift lies outside $[0,N]$, forcing $f(o_i(w'))=0$, or $b_7w'$ lies outside $[0,\widetilde r_7N]$, forcing $g_{7,i}(w')=0$. This proves the boundary condition of Section 15 for every row.

For an exceptional pair take $\Gamma_i=\Z^2$, $S_i=T_i=\varnothing$, $o_i$ the first coordinate modulo $L$, $g_{\ell,i}=0$ and $\tau_{\ell,h}=(h,0)^{\top}$. These data realize the assigned $A_\ell(i)=1$ with the same $f,H,L,C$, and give $J_i=0$.

\sub{Closing the estimate}
With $F_j$ extended to $G$ as in Section 4, \eqref{eq1} gives
\[
       C_{254}(f)=Q^{-64\cdot2^{254}}C_{254}(F_j)\le Q^{-10^{154}},
\]
since the cube product has $2^{254}$ factors. Sections 14--15 now yield
\[
 \E_i|J_i|^{128}\le J_{7,0}(f)<Q^{-70000},
 \qquad \E_i|J_i|\le(\E_i|J_i|^{128})^{1/128}<Q^{-540}.
\]
For ordinary pairs $B_i=J_i$, while $|B_i|\le1$ for exceptional pairs. Thus $\E_i B_i\le2Q^{-540}$. By \eqref{eq5} and Section 16 there is a constant $K_\ep$ independent of the inputs such that
\[
 C\sum_v\beta_v^2\ll_\ep Y^8Q^{512},\qquad
 \frac{C\sum_v\beta_v^2}{(Z/128)^2}\le K_\ep Q^{520}\le Q^{530}
\]
once $Q^{10}\ge K_\ep$. Substitution into the square bound of Section 16 gives
\[
 |\mathcal T|^2\le (Z/128)^2\,2Q^{-10}\le (Z/128)^2 .
\]
This proves \eqref{eq6} for all four choices of pivot.

\topic{18}{Conclusion}{Eliminating the forbidden set}
Fix $\ep,\delta,\lambda$ as in Section 3 and take $\xi$ from Section 11, with $w$ as in Section 4. Let $s\in[\lambda T,T]$ be an integer for which \eqref{eq1} holds with $d=254$ and $A=10^{154}$, uniformly in the indicated intervals and prime sets. Assume $s$ is sufficiently large in terms of $\ep$ and that $\lambda T\ge w+3$ and $T\ge w+2$. Take $\A,\B$ as in Section 3.

Use the ordered tuples $S_0$ from Section 12. At each row $a\in S_0$, the four values $X_{ai}$ are $m,n/t,m-n,m+n$, in that order. They are all $1\bmod4$, and $X_{ai}$ lies in
\[
 I_i=[e^{2k_i},e^{2k_i+2})\cap\Z\subseteq[1,N],\qquad |k_i-s|\le w+1 .
\]
In particular $2\le k_i$ and $k_i+1\le 2T$. Thus the bound on the forbidden fraction applies to all three bins with indices $k_i-1,k_i,k_i+1$.

\sub{From cardinality to weighted mass}
For each $i$ define two sets of rational primes and the mass of the central bin by
\[
 \mathcal U_i=\PP_{k_i}\setminus\B,\qquad
 \mathcal V_i=\B\cap(\PP_{k_i-1}\cup\PP_{k_i}\cup\PP_{k_i+1}),\qquad
 M_i=M_{\PP_{k_i}} .
\]
For $1\le h\le2T$ and $p\in\PP_h$, the inequalities $e^h\le p<3e^h$ and $h\le\log p< h+1\le 2h$ give
\[
 \frac{h}{3e^h}\le\frac{\log p}{p}\le\frac{2h}{e^h}.
\]
Consequently $M_{\B\cap\PP_h}\le 6\delta M_{\PP_h}$. Here $6\delta=6\ep^2/10000<1/4000$ because $\ep<1/2$. By Section 12 the $M_i$ are positive and the sum of the three bin masses at $i$ is at most $100M_i$. It follows that
\[
 \tfrac78 M_i\le M_{\mathcal U_i}\le M_i,\qquad
 M_{\mathcal V_i}\le\tfrac{100}{4000}M_i=\tfrac1{40}M_i\le\tfrac1{32}M_{\mathcal U_i}.
\]

\sub{Transferring the four weights}
Choose $P_i\in\{\mathcal U_i,\mathcal V_i\}$ separately at each position. Use the ordered weight and its model
\[
 A_i=\ind_{I_i}F_{P_i},\qquad L_i=\ind_{I_i}M_{P_i}\siev .
\]
Both satisfy the support and size conditions of \eqref{eq6} by Section 4. Each difference $A_i-L_i$ is an admissible discrepancy, since every prime in $P_i$ is $1\bmod4$ and its logarithm lies in $[k_i-1,k_i+2)$. Define the weighted count
\[
 \mathcal T(P_1,P_2,P_3,P_4)=\sum_{a\in S_0}\prod_{i=1}^4 A_i(X_{ai}).
\]
By \eqref{eq5}, the corresponding sum with the $L_i$ equals $Z\prod_{i=1}^4(M_{P_i}/M_i)$, where $Z>0$. At each row, suppressing the arguments $X_{ai}$, we have the identity
\[
 \prod_{i=1}^4 A_i-\prod_{i=1}^4 L_i
 =\sum_{j=1}^4\Bigl(\prod_{i<j}A_i\Bigr)(A_j-L_j)\Bigl(\prod_{i>j}L_i\Bigr).
\]
For each $j$ the absolute value of the sum over rows of that term is at most $Z/128$ by \eqref{eq6}. Hence
\[
 \left|\mathcal T(P_1,P_2,P_3,P_4)-Z\prod_{i=1}^4\frac{M_{P_i}}{M_i}\right|
 \le Z/32 .
\]

\sub{Excluding forbidden second factors}
Write $\mathcal T_{\mathcal U}=\mathcal T(\mathcal U_1,\mathcal U_2,\mathcal U_3,\mathcal U_4)$, and let $\mathcal T_i$ be the same sum with $\mathcal U_i$ replaced by $\mathcal V_i$ in position $i$ only. The model for $\mathcal T_{\mathcal U}$ lies between $(7/8)^4Z$ and $Z$. Each replacement reduces the model to at most $1/32$ of its original value. We obtain
\[
 \mathcal T_{\mathcal U}\ge \bigl((7/8)^4-1/32\bigr)Z\ge 15Z/32,\qquad
 \mathcal T_i\le Z/32+Z/32=Z/16 .
\]

Expand $\mathcal T_{\mathcal U}$. A term specifies a row $a$ and an ordered pair of primes $(p_i,q_i)$ at each position with $X_{ai}=p_iq_i$ and $p_i\in \mathcal U_i$. Its weight is $\prod_i(\log p_i)(\log q_i)>0$. Since $X_{ai}\in I_i$ and $p_i\in\PP_{k_i}$,
\[
      k_i-1<\log X_{ai}-\log p_i=\log q_i<k_i+2 .
\]
The congruences $p_i\equiv X_{ai}\equiv1\bmod4$ give $q_i\equiv1\bmod4$. Thus $q_i\in\B$ implies $q_i\in \mathcal V_i$.

For a fixed $i$ interchange $p_i$ and $q_i$ in every term with $q_i\in\B$, keeping the row and all other pairs unchanged. This maps those terms injectively into the expansion of $\mathcal T_i$. Indeed the new second factor satisfies $p_i\le X_{ai}\le N$, and interchanging again recovers the input. The weight is unchanged. This argument counts distinct Gaussian tuples separately even when they give the same $(m,n)$. It also permits repeated prime factors, with just one ordering when the two factors coincide.

By nonnegativity the weight of terms for which all eight primes avoid $\B$ is at least
\[
              \mathcal T_{\mathcal U}-\sum_{i=1}^4\mathcal T_i
                \ \ge\ (15/32-4/16)Z=7Z/32>0.
\]
A single row therefore supplies all four required factorizations. Both primes at position $i$ belong to the union of the three bins at $k_i$, so every factor $p$ lies in $\mathcal P_{\le 2T}\setminus\B$ and satisfies $|\log p-s|\le w+3$. We take $w_*=w+3$ throughout.

\topic{19}{Conclusion}{Obtaining the unrestricted limit}
\sub{Choosing one window before the prices}
Fix $0<\ep<1/2$. The construction of Sections 9--12 gives a finite family of possible sectors, moduli and values of $t$, depending only on $\ep$. In particular the same $\xi>0$ works in Section 11 for every admissible $\A$. Fix this $\xi$, hence $w$ and $w_*=w+3$. Take a common lower threshold $s_0$ for the estimates in Sections 9--18, with \eqref{eq1} as input. The bounds are uniform in $\A,\B$ and in the choices within this finite family.

Choose an integer $j>1/\ep$. Then $1/(128j^2)<\ep^2/128<\lambda$. By \eqref{eq1} with this $j,\xi$, $d=254$ and $A=10^{154}$, we can take arbitrarily large integer endpoints $T=V$ for which every integer $s\in[\lambda T,T]$ satisfies the required estimates. With $H=\ep^2T/16$ as in Section 3, choose such a $T$ large enough that
\[
 \lambda T\ge\max\{s_0,w+3\},\qquad T\ge w+2,\qquad H\ge2,\qquad
 \min\{2\lambda T\xi,T\}>4w_*^2 .
\]
Set $b=\lfloor\ep T/4\rfloor$. We have $0\le b\le 2T$, and $T$ may also be taken large enough that $\PP_b\ne\varnothing$, since $b\to\infty$ and $|\PP_b|\sim(e-1)e^b/(2b)$ by Section 10. For $p\in\PP_b$ write $\log p=\ep T/4+u$ with $|u|<1$. Then $\log p\le T$ and
\[
 \ep\log p-\frac{(\log p)^2}{T}
   =3H+\frac{\ep u}{2}-\frac{u^2}{T}
   \ge 3H-\frac{\ep}{2}-\frac1T\ge 2H .
\]

\sub{The margins for the two legs}
For arbitrary admissible $s,\A,\B$ the row found in Section 18 gives
\[
 m+in=\pi_1\pi_2\overline{\pi_3\pi_4},\qquad
 |\pi_i|^2\in\A,\qquad 0<n=td<m .
\]
The four factorizations yield four permitted prime factors each for $a=(m-n)(m+n)$ and $b'/(2t)=md$, where $b'=2mn$. We have $a^2+(b')^2=c^2$ with
\[
           c=m^2+n^2=\prod_{i=1}^4|\pi_i|^2<e^{4s+4}<e^{6T},
\]
since $s\le T$ and $T>2$. For $\theta=\arg(m+in)$ the ratios $a/c$ and $b'/c$ equal $\cos(2\theta)$ and $\sin(2\theta)$, respectively. By Section 11,
\[
 2s\log(c/a)\ge2\lambda T\xi>4w_*^2,\qquad
 2\lambda\log(c/b')>\log(2t)+1 .
\]
In the second margin we retain the full contribution of $2t$. Since $s\ge\lambda T$ and $\log(c/b')>0$,
\[
 \begin{aligned}
 2s\log(c/b')+(2s-T)\log(2t)
    &> T\bigl(\log(2t)+1\bigr)+(2s-T)\log(2t)\\
    &= T+2s\log(2t)>4w_*^2 .
 \end{aligned}
\]
This estimate holds also for $2s<T$. No restriction on the prime factors of $2t$ is needed. We have verified all parts of the criterion in Section 3 for the same $T,b$.

\sub{Growth of the maximum}
If $a(n)\le n^E$ for some positive integer $E$ and all $n\ge1$, take $\ep=1/(E+3)$ and choose the resulting $T,b$ above. Section 2 supplies prices for the finite list of triples with hypotenuse at most $e^{6T}$ and the integer $X=\prod_{p\in\PP_b}p$. Section 3 then chooses $s,\A,\B$ from these prices and obtains a triple on that list with $f(c)>\max\{f(a),f(b')\}$, a contradiction. Thus there is no polynomial ceiling. Monotonicity and supermultiplicativity, by the amplification in Section 1, now give
\[
                    \lim_{n\to\infty}\frac{\log a(n)}{\log n}=+\infty .
\]
\hfill$\square$

\Needspace{20\baselineskip}
\sub{Fourth powers of the leaves}
For each $n\ge2$ choose any preparation of $D_n=a(n)$ with largest leaf $K_n\le n$. Such a preparation exists by Section 1. For every sequence of these choices, $D_n\ge n\to\infty$ and
\[
   0\le\frac{\log K_n}{\log D_n}\le\frac{\log n}{\log a(n)}\longrightarrow0 .
\]
Write $\mathcal L_n$ for its leaves and $\ell_v$ for the label at $v$, counting every occurrence. Induction from the leaves using the equation at each join gives $\sum_{v\in\mathcal L_n}\ell_v^2=D_n^2$. Since $1\le\ell_v\le K_n$,
\[
 D_n^2\le \sum_{v\in\mathcal L_n}\ell_v^4\le K_n^2D_n^2,\qquad
 D_n^2/K_n^2\le |\mathcal L_n|\le D_n^2 .
\]
Since $K_n=D_n^{o(1)}$, we obtain
\[
         \sum_{v\in\mathcal L_n}\ell_v^4=D_n^{2+o(1)}=o(D_n^3).
\]
Indeed the ratio to $D_n^3$ is at most $n^2/a(n)\to0$, uniformly over the chosen preparations. Thus for every $\eta>0$ and $D_0\ge1$ there is a preparation with root $D\ge D_0$ and fourth-power sum less than $\eta D^3$. The number of leaves in the sequence above is $D_n^{2+o(1)}$, and the number of joins is $|\mathcal L_n|-1$ since each join combines two full subtrees.

\sub{Common divisors of the leaf labels}
For any $D\ge1$ put
\[
 R(D)=2^{\nu_2(D)}\prod_{p\equiv3\bmod4}p^{\nu_p(D)},
\]
where $p$ ranges over primes. Every leaf of a preparation of $D$ is divisible by $R(D)$. In fact, if $2\mid c$ then $a^2+b^2=c^2$ modulo four forces both legs to be even. For an odd $p\equiv3\bmod4$ dividing $c$, a nonzero leg modulo $p$ would give a square root of $-1$ on dividing by its square, contrary to Section 9. In each case the prime divides both legs. Dividing the triple by it and repeating proves the assertion for prime powers, which then propagates from the root to every leaf.

It follows that for a preparation with largest leaf $K$,
\[
 R(D)^2 D^2\le\sum_v\ell_v^4\le K^2D^2 .
\]
Indeed multiply $\ell_v^2$ by the lower and upper bounds for $\ell_v^2$ and sum. In particular the bound $\sum_v\ell_v^4\ge R(D)D^3$ fails for all sufficiently large roots $D_n$ above, since $R(D_n)\ge1$ and the ratio to $D_n^3$ tends to zero. Even after division of the entire tree by $R(D_n)$ the new root tends to infinity, as $R(D_n)\le K_n=D_n^{o(1)}$. The fourth-power sum divided by the cube of the new root equals the old ratio divided by $R(D_n)$.

\sub{Global prices}
Let $f$ be completely additive with $f(p)\le\log p$ on primes and $f(c)\le\max\{f(a),f(b)\}$ on every positive integer Pythagorean triple. In any preparation of $D$ with largest leaf $K$, factorization bounds each leaf price by $\log K$. Induction up the tree gives $f(D)\le\log K$. This bound is uniform over all such functions. For every $\eta>0$ and all sufficiently large $n$, every such $f$ therefore satisfies $f(D_n)\le\log K_n<\eta\log D_n$. Even an infinite family of these prices cannot supply, at every $D>1$, a member with $f(D)\ge\eta\log D$.

\clearpage
\pdfbookmark[1]{References}{references}
\markboth{References}{}
\begingroup
\small
\raggedright
\renewcommand{\refname}{\sffamily\color{ink}References}

\endgroup
\end{document}